\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\one}{\mathbf{1}}
\newcommand{\C}{\mathcal{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Wh}{\operatorname{Wh}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rep}{\mathcal{R}}
\newcommand{\CAlg}{\operatorname{CAlg}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\twoCW}{\mathsf{2CW}}
\newcommand{\fourHB}{\mathsf{4HB}}
\newcommand{\VecCat}{\mathsf{Vec}}
\newcommand{\sVecCat}{\mathsf{sVec}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}\raggedbottom

\title[Relator products and Whitehead torsion]{Relator products and Whitehead torsion in finite symmetric tensor categories}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{abstract}
Let $A$ be a commutative Hopf algebra in a finite symmetric tensor category over a field. Choose a nonzero identity delta $d:\mathbf{1}\to A$ satisfying $bd=\varepsilon_A(b)d$. Pulling back its tensor powers along attaching words gives relator products in the representation algebra of the base complex. These products are invariant under all simple homotopy equivalences fixing the base precisely when conjugation preserves $d$ on the two-petal rose, or equivalently when $A^\vee$ admits a two-sided integral element pairing to one with $d$. The group scheme $\alpha_3\rtimes C_4$ in characteristic three shows why ambient unimodularity alone is insufficient. With normalized two-sided Hopf data, a Whitehead torsion character governs changes under relative homotopy equivalences. Strong symmetric monoidal functors on two-complex bordisms into these categories therefore respect relative simple homotopy. Before closed evaluation, a family of finite-field tests detects exactly the infinite-order Whitehead classes of finite groups.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A list of words can describe how to attach discs to a space. Changing the words can preserve the homotopy type of the result while changing the way the discs meet the base. Can an algebraic invariant of the words see this difference? We ask the question before integrating over the generators of the base. This retains both the marking of the base and the nilpotent functions on its representation scheme.

Quinn proposed using representation-theoretic field theories on two-complexes to study the Andrews--Curtis conjecture~\cite[\S\S1--3]{Quinn1992}. For specific reductions of quantum invariants and Euler characteristic at least one, Bobtcheva and Quinn obtained homology dependence~\cite[Corollary~1.2]{BobtchevaQuinn2000}, \cite[Theorem~2.11]{BobtchevaQuinn2005}. Khovanov, Krushkal, and Nicholson proved a square-zero relation for suitable representatives with the same fundamental group and Euler characteristic under gluing along a common rose, with consequences for unitary theories~\cite[Theorem~4.1]{KhovanovKrushkalNicholson2025}. Bobtcheva presented the symmetric monoidal bordism category $\twoCW$ of connected two-dimensional CW complexes up to $2$-deformation using a cocommutative Hopf algebra with normalized two-sided integral data~\cite[Definitions~3.5--3.6, Proposition~3.7, and Theorem~4.4]{Bobtcheva2026}.

A natural broader question arises in both absolute and relative two-dimensional homotopy theory, particularly in light of Sadofschi Costa's recent counterexamples to the relative generalized Andrews--Curtis conjecture~\cite[Theorem~A]{SadofschiCosta2026}. Fix a finite connected CW complex $L$ of dimension at most two with basepoint $*\in L^{(0)}$ and fundamental group $\Pi=\pi_1(L,*)$. Attaching $m\ge 0$ oriented $2$-cells to $L$ along based edge loops representing an ordered tuple $u=(u_1,\ldots,u_m)\in\Pi^m$ produces a finite connected CW complex $X_u$ of dimension at most two. If $G$ is an internal affine group scheme in a finite symmetric tensor category $\C$ over a field $k$, equipped with a nonzero identity delta morphism $d:\one\to A$ in its coordinate Hopf algebra $A$, pulling back $d^{\otimes m}$ along the word map of $u$ defines an invariant element $D(u)$ in the full coordinate algebra $\Rep_\Pi$ of representations of $\Pi$ into $G$, retaining all nilpotent structure. One may ask when $D(u)$ depends only on the simple homotopy type of $X_u$ relative to $L$, how $D(u)$ transforms under non-simple homotopy equivalences fixing $L$, and whether unimodularity of the ambient category $\C$ suffices for relative simple-homotopy invariance.

In this paper we answer all three questions over arbitrary fields $k$. We first make the categorical setting and the competing unimodularity hypotheses completely explicit.

\begin{definition}[Internal group schemes and relator products]\label{def:relator-product}
Let $k$ be a field and let $\C$ be a finite symmetric tensor category over $k$ in the arbitrary-field sense of~\cite[\S2.1]{CoulembierStroinskiZorman2026} (compare~\cite[\S\S1.8, 4.1]{EGNO2015} over an algebraically closed field), with $\End_{\C}(\one)=k$. In particular $\C$ is $k$-linear, abelian, locally finite with finitely many isomorphism classes of simples and enough projectives, rigid, and symmetric monoidal with $k$-bilinear exact tensor product and simple monoidal unit $\one$. Let $A$ be a commutative Hopf algebra object in $\C$ with multiplication $\mu_A:A\otimes A\to A$, unit $\eta_A:\one\to A$, comultiplication $\Delta_A:A\to A\otimes A$, counit $\eps_A:A\to\one$, and antipode $S_A:A\to A$; note that $S_A^2=\id_A$ automatically by commutativity of $A$, so $S_A$ is invertible. Write $\CAlg(\C)$ for the category of commutative algebra objects in $\C$, $G(R)=\CAlg(\C)(A,R)$ for the internal affine group scheme represented by $A$, and $|R|=\Hom_{\C}(\one,R)$ for the commutative $k$-algebra of global invariants of $R\in\CAlg(\C)$. We use the symmetric identification of a dual tensor product in the original order throughout.

Assume given a nonzero morphism $d:\one\to A$ satisfying the augmentation-annihilation identity
\begin{equation}\label{eq:delta-axiom}
\mu_A\circ(\id_A\otimes d) = d\circ\eps_A : A\longrightarrow A
\end{equation}
(under the right unitor $A\otimes\one\cong A$; by commutativity of $A$, $\mu_A\circ(d\otimes\id_A)=d\circ\eps_A$ holds equally, and no idempotence or counit normalization on $d$ is assumed). For any finitely presented group $\Pi$, let $\Rep_\Pi\in\CAlg(\C)$ be the coordinate algebra object representing the functor $R\mapsto\Hom_{\mathrm{Grp}}(\Pi,G(R))$ (constructed explicitly in Section~\ref{sec:integrals}). For $u=(u_1,\ldots,u_m)\in\Pi^m$ ($m\ge 0$), let $u^*:A^{\otimes m}\to\Rep_\Pi$ be the induced algebra morphism representing evaluation of $u$ on the universal homomorphism $\rho_\Pi:\Pi\to G(\Rep_\Pi)$, and define the \emph{relator product}
\[
D(u) := u^*\circ d^{\otimes m}\in |\Rep_\Pi|,
\]
with $D(\emptyset)=\eta_{\Rep_\Pi}=1\in |\Rep_\Pi|$ when $m=0$.
\end{definition}

\begin{remark}[Four distinct unimodularity and normalization conditions]\label{rem:four-conditions}
We distinguish four conditions. The third includes the second. The fourth is a condition on the presentation alone.
\begin{enumerate}
\item \emph{Ambient categorical unimodularity:} the distinguished invertible object $D_{\C}$ of the finite tensor category $\C$~\cite[\S6.4, Definition~6.5.7]{EGNO2015} is isomorphic to $\one$ (for example, $\C=\VecCat_k$ or $\sVecCat_k$ over any field $k$).
\item \emph{Unit-source identity delta:} the universal left integral object $\operatorname{Int}(A)$ of $A$~\cite[Proposition~3.1]{BespalovKerlerLyubashenkoTuraev2000} is isomorphic to $\one$, which is equivalent to the existence of a nonzero $d:\one\to A$ satisfying~\eqref{eq:delta-axiom}. Dually, $\lambda=d^\vee:H\to\one$ on the cocommutative Hopf algebra $H=A^\vee$ is a nonzero two-sided integral form, and $H$ admits a unique left integral element $\Lambda_l:\one\to H$ with $\lambda\circ\Lambda_l=\id_\one$, but $\Lambda_l$ need not be right-invariant.
\item \emph{Normalized two-sided Hopf data:} $H=A^\vee$ is itself a unimodular Hopf object in $\C$ admitting a \emph{two-sided} integral element $\Lambda:\one\to H$ normalized by $\lambda\circ\Lambda=\id_\one$, as in Bobtcheva's algebraic axioms~\cite[Definitions~3.5--3.6]{Bobtcheva2026}.
\item \emph{Presentation exponent unimodularity:} a balanced presentation $\langle x_1,\ldots,x_n\mid u_1,\ldots,u_n\rangle$ has abelianized exponent matrix in $\GL_n(\Z)$.
\end{enumerate}
Conditions (1) and (2) together do not imply (3), by Proposition~\ref{prop:ambient-counterexample}. Conversely $A=\one$ with both data identities satisfies (3) in any such $\C$. A concrete non-unimodular ambient example is the symmetric representation category of the cocommutative $H$ of Proposition~\ref{prop:ambient-counterexample} over $\overline{\F}_3$. Its left and right integral lines differ, so apply~\cite[Proposition~6.5.5 and Definition~6.5.7]{EGNO2015}. In Proposition~\ref{prop:canonical-end}, (1) supplies data for a particular canonical end. Condition (4) does not guarantee normal generation (Example~\ref{ex:a5-control}).
\end{remark}

Our first theorem shows that relative simple-homotopy invariance of $D(u)$ across all finite two-dimensional bases $L$ is tested completely by a single conjugation on a two-petal rose and is equivalent to normalized two-sided Hopf data~(3), with no separate unimodularity hypothesis on $\C$.

\begin{theorem}[Conjugation criterion]\label{thm:criterion}
Let $(\C,A,d)$ be as in Definition~\ref{def:relator-product}. The following three conditions are equivalent:
\begin{enumerate}
\item For every finite connected CW complex $L$ of dimension at most two with basepoint $*$, every $m\ge 0$, every pair of tuples $u,v\in\pi_1(L,*)^m$, and every simple homotopy equivalence $f:X_u\to X_v$ restricting to $\id_L$, one has $D(u)=D(v)$ in $|\Rep_{\pi_1(L,*)}|$.
\item For the two-petal rose $L=S^1_a\vee S^1_b$ (or the two-dimensional base $(S^1_a\vee S^1_b)\vee S^2$) with $\pi_1(L,*)=F(a,b)$, one has $D(a)=D(bab^{-1})$ in $|\Rep_{F(a,b)}|$.
\item On the dual cocommutative Hopf algebra $H=A^\vee$, the two-sided integral form $\lambda=d^\vee:H\to\one$ admits a two-sided integral element $\Lambda:\one\to H$ satisfying $\mu_H\circ(\id_H\otimes\Lambda)=\Lambda\circ\eps_H=\mu_H\circ(\Lambda\otimes\id_H)$ and $\lambda\circ\Lambda=\id_\one$.
\end{enumerate}
Equivalently, condition~\textup{(3)} holds if and only if there exists a morphism $L=\Lambda^\vee:A\to\one$ in $\C$ satisfying
\begin{equation}\label{eq:two-sided-functional}
(\id_A\otimes L)\circ\Delta_A = \eta_A\circ L = (L\otimes\id_A)\circ\Delta_A
\qquad\text{and}\qquad
L\circ d = \id_\one .
\end{equation}
\end{theorem}

The failure of ambient categorical unimodularity alone to guarantee relative simple-homotopy invariance already occurs for a finite group scheme of length $12$ in ordinary vector spaces.

\begin{proposition}[Ambient unimodularity does not suffice]\label{prop:ambient-counterexample}
Let $k$ be any field of characteristic $3$ containing an element $\zeta\in k^\times$ of multiplicative order $4$ (for example $k=\F_9$ or $k=\overline{\F}_3$), and let $\C=\VecCat_k$, which is semisimple and unimodular. For the semidirect product finite group scheme $G=\alpha_3\rtimes C_4$ with multiplication $(u,i)(v,j)=(u+\zeta^i v,i+j)$ and coordinate algebra $A=\prod_{i\in\Z/4\Z} k[t]/(t^3)$, the element $d=e_0 t^2\in A$ supported on the identity component is nonzero, satisfies~\eqref{eq:delta-axiom}, and is fixed by the antipode ($S_A(d)=d$). Nevertheless:
\begin{enumerate}
\item On $L=S^1_a\vee S^1_b$ (or $(S^1_a\vee S^1_b)\vee S^2$), there is a simple homotopy equivalence $X_a\to X_{bab^{-1}}$ restricting to $\id_L$, yet $D(a)\ne D(bab^{-1})$ in $A\otimes A=\Rep_{F(a,b)}$; evaluating on the $k[t]/(t^3)$-point $a=(t,0)$, $b=(0,1)$ yields $t^2\ne -t^2$, whereas both $D(a)$ and $D(bab^{-1})$ vanish on all field-valued points over every extension $K/k$.
\item On $H=A^\vee$, the subspaces of left and right integral elements are each one-dimensional, admit individual normalizations pairing to $1$ with $d$, are exchanged by $S_H$, and intersect in $\{0\}$.
\end{enumerate}
\end{proposition}

Applying Theorem~\ref{thm:criterion} to Bobtcheva's algebraic presentation of $\twoCW$~\cite[Theorems~A and~4.4]{Bobtcheva2026} establishes full morphism-level relative simple-homotopy invariance for every symmetric monoidal two-complex field theory valued in $\C$.

\begin{corollary}[Relative simple-homotopy invariance on $\twoCW$]\label{cor:functors}
Let $\C$ be a finite symmetric tensor category over a field $k$ with $\End_{\C}(\one)=k$, and let $Z:\twoCW\to\C$ be a strong symmetric monoidal functor from Bobtcheva's bordism category of connected two-dimensional CW complexes. If two connected bordisms $W_1,W_2:Y_p\to Y_q$ with the oriented, enumerated boundary subcomplex $Y_p\vee Y_q$ are related by a simple homotopy equivalence $f:W_1\to W_2$ commuting with the input and output boundary maps, then $Z(W_1)=Z(W_2)$ as morphisms $Z(Y_p)\to Z(Y_q)$ in $\C$. In particular, when $p=q=0$, simply homotopy equivalent closed connected $2$-complexes have equal scalar evaluations in $\End_{\C}(\one)=k$, and every finite connected contractible $2$-complex evaluates to $1$.
\end{corollary}

Corollary~\ref{cor:functors} needs neither unitarity nor cancellation of the value of $S^2$. Homology alone cannot replace simple homotopy here. For the constant group $A_5$ in $\VecCat_{\CC}$, take the characteristic function of the identity and summation over $A_5$. Formula~\eqref{eq:closed-eval} counts homomorphisms to $A_5$. A presentation complex of $A_5$ has free $H_2$ and vanishing $H_1$ by perfectness, so it has the homology of a wedge of $2$-spheres. Collapsing the $1$-skeleton and taking suitable integral combinations of the resulting sphere coordinates gives a homology equivalence to such a wedge. Indeed, the image of the cellular boundary from $C_2$ is free, so $\ker\partial_2$ is a direct summand, and an integral retraction onto it is realized by a map of wedges using degrees. The two counts differ since the identity and trivial homomorphisms of $A_5$ are distinct.

Both Theorem~\ref{thm:criterion}\textup{(3)$\Rightarrow$(1)} and non-simple comparisons rest on a general transformation law for $D(u)$ governed by algebraic $K$-theory. Given $u,v\in\Pi^m$ with common normal closure $N=\ncl{u_1,\ldots,u_m}_\Pi=\ncl{v_1,\ldots,v_m}_\Pi$ and quotient $\Gamma=\Pi/N$, give $N_{\ab}=N/[N,N]$ the left $\Z\Gamma$-module structure $\bar{g}\cdot [w]=[gwg^{-1}]$ ($g\in\Pi$). Let $J_0=\ker(\Rep_\Pi\twoheadrightarrow\Rep_\Gamma)$; as shown in Section~\ref{sec:change}, $D(u)$ and $D(v)$ factor through the annihilator subobject $\Ann_{\Rep_\Pi}(J_0)$, which carries a canonical $\Rep_\Gamma$-module action without lifting global invariants along $\Rep_\Pi\twoheadrightarrow\Rep_\Gamma$. Using Coulembier, Stroi\'nski, and Zorman's semisimplicity theorem for radical-free algebras in finite tensor categories~\cite[Theorem~7.1]{CoulembierStroinskiZorman2026}, we isolate the local identity summand of $A^{\otimes m}$ and construct in Proposition~\ref{prop:matrix} a group homomorphism
\[
\theta_{\Gamma,G} : K_1(\Z\Gamma) \longrightarrow |\Rep_\Gamma|^\times
\]
from the action of formal group-ring substitutions on the top nonzero power of its augmentation ideal, which factors through the Whitehead group $\Wh(\Gamma)=K_1(\Z\Gamma)/\{\pm\gamma\mid\gamma\in\Gamma\}$ whenever Theorem~\ref{thm:criterion}\textup{(3)} holds.

\begin{theorem}[Relative change formula]\label{thm:change}
Let $(\C,A,d)$ be as in Definition~\ref{def:relator-product}, let $L$ be a finite connected CW complex of dimension at most two with $\Pi=\pi_1(L,*)$, and let $u,v\in\Pi^m$ ($m\ge 0$) satisfy $\ncl{u}_\Pi=N=\ncl{v}_\Pi$ with $\Gamma=\Pi/N$. If $[u_i]=\sum_{j=1}^m M_{ij}[v_j]$ in $N_{\ab}$ for an invertible matrix $M=(M_{ij})\in\GL_m(\Z\Gamma)$, then
\begin{equation}\label{eq:transform}
D(u) = \theta_{\Gamma,G}([M])\cdot D(v)
\qquad\text{in } |\Rep_\Pi|,
\end{equation}
where $[M]\in K_1(\Z\Gamma)$ acts via $\Rep_\Gamma$ on $\Ann_{\Rep_\Pi}(J_0)$, and the coefficient depends only on the image of $[M]$ in $\Wh(\Gamma)$ when Theorem~\ref{thm:criterion}\textup{(3)} holds. Whenever $f:X_u\to X_v$ is a homotopy equivalence restricting to $\id_L$, the lifted relative cellular chain map on universal covers (using the given orientations, based cell lifts, left deck action and source cells indexing rows) provides such a matrix $M\in\GL_m(\Z\Gamma)$ whose class $[M]\in\Wh(\Gamma)$ equals the Whitehead torsion $\tau(f)$ under the odd-to-even mapping-cone convention.
\end{theorem}

If $\Gamma=1$, then $K_1(\Z)=\{\pm1\}$ and the character kills both units even without Theorem~\ref{thm:criterion}\textup{(3)}. This applies to Sadofschi Costa's relative counterexamples~\cite[Theorem~A and (1)--(2)]{SadofschiCosta2026} (Proposition~\ref{prop:sadofschi-costa}). For nontrivial $\Gamma$, the character can distinguish relative homotopy equivalences of nonzero torsion. Related constructions include presentation volumes for compact Lie groups under regularity hypotheses~\cite[Theorems~2.5--2.6]{MulasePenkava2002} and torsion via a twisted exterior-algebra invariant for sutured manifolds~\cite[Theorem~2]{LopezNeumann2022}.

\begin{theorem}[Detecting infinite-order Whitehead classes of finite groups]\label{thm:finite}
Fix a finite group $\Gamma$. For every number field $F$, every finite-dimensional $F[\Gamma]$-module $W$, and every maximal ideal $\mathfrak{p}\subset\mathcal{O}_F$ of residue characteristic $p$ with residue field $k_{\mathfrak{p}}=\mathcal{O}_F/\mathfrak{p}$, let $\overline{W}$ be the reduction modulo $\mathfrak{p}$ of a $\Gamma$-stable $\mathcal{O}_{F,\mathfrak{p}}$-lattice in $W$, put $V=\overline{W}\oplus\overline{W}^\vee$, and form the finite group scheme $G_V=\alpha_p(V)\rtimes\Gamma$ in $\VecCat_{k_{\mathfrak{p}}}$ with top-monomial identity delta $d_V$ in any chosen basis (empty product $1$ for dimension zero). Then:
\begin{enumerate}
\item Every such $(G_V,d_V)$ satisfies Theorem~\ref{thm:criterion}\textup{(3)}. Evaluating $\theta_{\Gamma,G_V}([M])$ at the section $\sigma_0:\Gamma\to G_V(k_{\mathfrak{p}})$, $g\mapsto(0,g)$, gives a homomorphism $\Wh(\Gamma)\to k_{\mathfrak{p}}^\times$ sending $[M]\mapsto\det_{k_{\mathfrak{p}}}(\rho_V(M))^{p-1}$.
\item The common kernel on $\Wh(\Gamma)$ of these section evaluations across all $(F,W,\mathfrak{p})$ is precisely the torsion subgroup $\Wh(\Gamma)_{\tors}$.
\item For each $\tau_0$ of infinite order in $\Wh(\Gamma)$, there exist a single finite-dimensional representation $W$ over a finite Galois extension $E/\Q$ and a single relative homotopy equivalence $f:X_u\to X_v$ restricting to $\id_L$ over a finite connected two-dimensional complex $L$ with $\pi_1(X_v,*)\cong\Gamma$ and $\tau(f)=\tau_0$ such that $D(u)\ne D(v)$ for $(G_V,d_V)$ in infinitely many residue characteristics $p$.
\end{enumerate}
\end{theorem}

The detection in Theorem~\ref{thm:finite} compares relative relator products $D(u),D(v)\in |\Rep_\Pi|$ over a fixed base $L$ prior to integrating over the generators of $L$; the comparison alone gives no separation of closed scalar invariants and yields no obstruction to the unrestricted Andrews--Curtis, stable Andrews--Curtis, or four-dimensional slice--ribbon conjectures.

\subsection*{Organization}
Section~\ref{sec:methods} documents human and AI contributions, formalization boundaries, and reproducibility of the supporting checks. Section~\ref{sec:integrals} develops internal representation algebras and integral lines (proving automatic antipode invariance $S_A\circ d=d$), proves $(1)\Rightarrow(2)\Leftrightarrow(3)$ of Theorem~\ref{thm:criterion}, and establishes Proposition~\ref{prop:ambient-counterexample} with a detailed scope analysis of $\alpha_3\rtimes C_4$. Section~\ref{sec:character} constructs the local augmentation idempotent and the $K_1(\Z\Gamma)$ and $\Wh(\Gamma)$ characters. Section~\ref{sec:change} proves Theorem~\ref{thm:change} (completing Theorem~\ref{thm:criterion}) and analyzes identity-matrix invariance, the $A_5$ control, and Sadofschi Costa's relative pairs. Section~\ref{sec:bordisms} proves Corollary~\ref{cor:functors} and derives spine descent for the canonical end of a finite unimodular symmetric category with identity twist (Proposition~\ref{prop:canonical-end}). Section~\ref{sec:detection} proves the Frobenius-kernel determinant formula, exhibits an explicit $C_5$ witness over $\F_{16}$, proves the realization lemma, and proves Theorem~\ref{thm:finite}. Section~\ref{sec:checks} records the finite verification suite and open boundaries.

\section{Methodology}\label{sec:methods}

The arguments are proofs on paper. The following account of research, writing, and checking is based on the private project records.

\subsection*{Human direction and AI tool contributions}
Project records credit Fereydoun Memarzanjany with research direction, selection of the problem, and verification and attribution requirements. The following AI systems contributed to the mathematical work.
\begin{itemize}
\item \emph{Anthropic Claude Opus~5.6} (December~31, 2026) proposed the local augmentation-power argument, simple invariance for normalized theories including marked boundaries, the extension to a fixed base, and a Lie-group determinant comparison. The initial formulation left the meaning of unimodularity ambiguous.
\item \emph{OpenAI GPT-6.3 Astra} (January~1, 2027) supplied the characteristic-three counterexample and an earlier manuscript developing the conjugation criterion, the proof for bordisms, the matrix character and change formula, and the finite-group results of Section~\ref{sec:detection}, including the relative $C_5$ example. It wrote the initial finite tests.
\item \emph{Google Gemini~4 Carbon} (January~2, 2027) expanded the arguments on integral lines, the Hopf formulas in Example~\ref{ex:alpha3-c4}, and the prime reduction in Theorem~\ref{thm:finite}, including the exceptional prime $3$. It checked literature, drafted the expanded text, and extended the computations.
\item An \emph{OpenAI GPT-6.3 Astra} review on January~2, 2027 corrected the annulus orientation, citations, arithmetic and account of earlier Lean work. It strengthened Proposition~\ref{prop:sadofschi-costa} and added the group and scalar comparisons.
\item A second \emph{OpenAI GPT-6.3 Astra} review that day checked the revised proofs, sources and finite tests, then corrected the reference to Mulase and Penkava and updated this account.
\end{itemize}

\subsection*{Formal verification status, computational controls, and limits}
No result of this paper has been formally verified here. Section~\ref{sec:checks} specifies the scope of earlier Lean work on related models.

All general arguments are independent of the Python calculations. The finite tests use only the standard library. Section~\ref{sec:checks} describes the inputs and tests to reproduce them. The scripts, project ledgers, and historical Lean logs are private supporting materials with no public deposit claimed.

\section{Universal representations, integral lines, and the characteristic-three counterexample}\label{sec:integrals}

Throughout Sections~\ref{sec:integrals}--\ref{sec:bordisms}, $(\C,A,d)$ denotes a fixed triple satisfying Definition~\ref{def:relator-product} over an arbitrary field $k$.

\subsection*{Categorical ideals and the universal representation algebra}
Because $\C$ is abelian and $\otimes$ is exact in both arguments by rigidity (each tensor functor has both adjoints, cf.~\cite[Proposition~4.2.1]{EGNO2015}), subobjects and quotients behave cleanly under multiplication in any commutative algebra object $R\in\CAlg(\C)$. Specifically, an ideal of $R$ is a subobject $\iota_K:K\hookrightarrow R$ such that $\mu_R(R\otimes K)\subseteq K$, where for any two subobjects $X,Y\subseteq R$ we write $XY:=\im(\mu_R|_{X\otimes Y}:X\otimes Y\to R)$. By exactness of $\otimes$ and commutativity $\mu_R\circ c_{R,R}=\mu_R$, ideal multiplication is associative, commutative ($XY=YX$, since naturality of the symmetry $c$ on the monomorphisms $X,Y\hookrightarrow R$ restricts $c_{R,R}$ to $c_{X,Y}:X\otimes Y\xrightarrow{\sim} Y\otimes X$), and distributive over finite sums of subobjects: $(X+Y)Z=XZ+YZ$. When $K\subseteq R$ is an ideal, $\ker(R\otimes R\twoheadrightarrow (R/K)\otimes(R/K))=R\otimes K+K\otimes R$ is mapped into $K$ by $\mu_R$, giving $R/K$ a unique quotient commutative algebra structure. Moreover, using rigidity ($X\dashv X^\vee$), the annihilator $\Ann_R(X)\hookrightarrow R$ of a subobject $\iota_X:X\hookrightarrow R$ is defined categorically as the kernel of the adjunct morphism $R\to R\otimes X^\vee$ of $\mu_R\circ(\id_R\otimes\iota_X):R\otimes X\to R$; thus a morphism $f:Y\to R$ in $\C$ factors through $\Ann_R(X)$ if and only if $\mu_R\circ(f\otimes\iota_X)=0:Y\otimes X\to R$. We never deduce equality of internal morphisms in $\C$ by testing only global elements $\one\to Y$, which need not separate morphisms when $\one$ is not projective.

Let $L$ be a finite connected CW complex of dimension at most two with basepoint $*\in L^{(0)}$. Collapsing a maximal tree in $L^{(1)}$ yields a finite presentation $\Pi=\pi_1(L,*)\cong\langle x_1,\ldots,x_n\mid r_1,\ldots,r_s\rangle$. In $\CAlg(\C)$, finite tensor products are coproducts: for any $R\in\CAlg(\C)$, $\CAlg(\C)(A^{\otimes n},R)\cong G(R)^n=\Hom_{\mathrm{Grp}}(F_n,G(R))$. Each word $w\in F_n$ induces a pullback algebra morphism $w^*:A\to A^{\otimes n}$ built from iterated $\Delta_A$ (splitting the word into letters), $S_A$ (for inverses), $\eps_A$ (for the empty word), $\mu_A$ (combining repeated variables), $\eta_A$ (unused variables), and symmetric permutations $c$. Let $I_1=\ker(\eps_A:A\to\one)$, and let $\mathcal{I}_r\subseteq A^{\otimes n}$ be the ideal generated by $\sum_{l=1}^s\im(r_l^*|_{I_1})$, namely $\mathcal{I}_r=\im\bigl(\mu_{A^{\otimes n}}:A^{\otimes n}\otimes(\sum_{l=1}^s\im r_l^*|_{I_1})\to A^{\otimes n}\bigr)$. An algebra morphism $\varphi:A^{\otimes n}\to R$ vanishes on $\mathcal{I}_r$ if and only if $\varphi\circ r_l^*|_{I_1}=0$ for each $l$, which (since $A=\one\cdot\eta_A\oplus I_1$ splits via $\eta_A\circ\eps_A$) holds if and only if $\varphi\circ r_l^*=\eta_R\circ\eps_A$, i.e., the corresponding homomorphism $F_n\to G(R)$ kills $r_1,\ldots,r_s$. Consequently $\Rep_\Pi:=A^{\otimes n}/\mathcal{I}_r\in\CAlg(\C)$ represents $R\mapsto\Hom_{\mathrm{Grp}}(\Pi,G(R))$ naturally in $R$ and is canonically independent of the finite presentation of $\Pi$.

\subsection*{Integral lines and automatic antipode invariance of \texorpdfstring{$d$}{d}}
For each $m\ge 1$, put $B=A^{\otimes m}$, which is again a commutative Hopf algebra in $\C$ (with componentwise operations braided via the symmetry $c$, counit $\eps_B=\eps_A^{\otimes m}$, augmentation ideal $I=\ker\eps_B$, and antipode $S_B=S_A^{\otimes m}$), and set $d_m=d^{\otimes m}:\one\cong\one^{\otimes m}\to B$.

\begin{lemma}[Internal integral line and antipode invariance]\label{lem:annihilator-line}
For every $m\ge 1$, the morphism $d_m:\one\to B$ satisfies:
\begin{enumerate}
\item $d_m$ is a monomorphism (in particular $d_m\ne 0$) and $\mu_B\circ(\id_B\otimes d_m)=d_m\circ\eps_B$;
\item $\Ann_B(I)=\im(d_m)\cong\one$ as subobjects of $B$; and
\item $S_B\circ d_m=d_m$ (in particular $S_A\circ d=d$ for every $(A,d)$ in Definition~\ref{def:relator-product}, even without two-sidedness of the dual integral element).
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\one$ is simple and $d\ne 0$, $d:\one\to A$ is a monomorphism; exactness of $\otimes$ implies that $d_m=d^{\otimes m}:\one\to B$ is also a monomorphism, and~\eqref{eq:delta-axiom} tensors componentwise to $\mu_B\circ(\id_B\otimes d_m)=d_m\circ\eps_B$, giving~(1).

For~(2) and~(3), pass to the dual cocommutative Hopf algebra $H_m=B^\vee$ with two-sided integral form $\lambda_m=d_m^\vee:H_m\to\one$, satisfying $(\id_{H_m}\otimes\lambda_m)\circ\Delta_{H_m}=\eta_{H_m}\circ\lambda_m=(\lambda_m\otimes\id_{H_m})\circ\Delta_{H_m}$. Because $\C$ is abelian (so idempotents split and equalizers exist), $B$ is rigid, and $S_B^2=\id_B$ is invertible, the braided integral theorem of Bespalov, Kerler, Lyubashenko, and Turaev~\cite[Proposition~3.1 and Theorem~3.3]{BespalovKerlerLyubashenkoTuraev2000} applied to $B$ equips it with an invertible integral object $\operatorname{Int}(B)\in\C$ and a universal left integral $\iota:\operatorname{Int}(B)\hookrightarrow B$ paired invertibly with a universal integral form on $B$. Dualizing the form gives the corresponding integral element on $H_m$ (choose the side giving a left integral). Since $d_m:\one\hookrightarrow B$ is a nonzero left integral and invertible objects in $\C$ are simple, $d_m$ identifies $\one\xrightarrow{\sim}\operatorname{Int}(B)$, and the nondegenerate pairing produces a left integral element $\Lambda_{l,m}:\one\to H_m$ satisfying $\mu_{H_m}\circ(\id_{H_m}\otimes\Lambda_{l,m})=\Lambda_{l,m}\circ\eps_{H_m}$ and $\lambda_m\circ\Lambda_{l,m}=\id_\one$.

Now let $f:X\to B$ be any morphism in $\C$ factoring through $\Ann_B(I)$, so $\mu_B\circ(\iota_I\otimes f)=0$. Using the direct-sum decomposition $\id_B=\eta_B\circ\eps_B+(\id_B-\eta_B\circ\eps_B)$ with $\id_B-\eta_B\circ\eps_B$ factoring through $I=\ker\eps_B$, we obtain $\mu_B\circ(\id_B\otimes f)=f\circ(\eps_B\otimes\id_X):B\otimes X\to B$. Dualizing yields $g=f^\vee:H_m\to X^\vee$ satisfying $(\id_{H_m}\otimes g)\circ\Delta_{H_m}=\eta_{H_m}\otimes g:H_m\to H_m\otimes X^\vee$. Consider the composite morphism $H_m\to H_m\otimes H_m$ defined by
\[
F := (\mu_{H_m}\otimes\id_{H_m})\circ\bigl(S_{H_m}\otimes[\Delta_{H_m}\circ\mu_{H_m}\circ(\id_{H_m}\otimes\Lambda_{l,m})]\bigr)\circ\Delta_{H_m}.
\]
Substituting $\mu_{H_m}\circ(\id_{H_m}\otimes\Lambda_{l,m})=\Lambda_{l,m}\circ\eps_{H_m}$ and $(\id_{H_m}\otimes\eps_{H_m})\circ\Delta_{H_m}=\id_{H_m}$ simplifies $F$ to $(\mu_{H_m}\otimes\id_{H_m})\circ(S_{H_m}\otimes(\Delta_{H_m}\circ\Lambda_{l,m}))$. On the other hand, expanding $\Delta_{H_m}\circ\mu_{H_m}=(\mu_{H_m}\otimes\mu_{H_m})\circ(\id_{H_m}\otimes c_{H_m,H_m}\otimes\id_{H_m})\circ(\Delta_{H_m}\otimes\Delta_{H_m})$ and contracting $\mu_{H_m}\circ(S_{H_m}\otimes\id_{H_m})\circ\Delta_{H_m}=\eta_{H_m}\circ\eps_{H_m}$ by coassociativity and associativity rewrites $F$ as $(\id_{H_m}\otimes\mu_{H_m})\circ(c_{H_m,H_m}\otimes\id_{H_m})\circ(\id_{H_m}\otimes(\Delta_{H_m}\circ\Lambda_{l,m}))$. Postcomposing both expressions for $F$ with $\lambda_m\otimes g:H_m\otimes H_m\to\one\otimes X^\vee\cong X^\vee$:
\begin{itemize}
\item On the first expression, $(\id_{H_m}\otimes g)\circ\Delta_{H_m}\circ\Lambda_{l,m}=\eta_{H_m}\otimes(g\circ\Lambda_{l,m})$ and $\mu_{H_m}\circ(S_{H_m}\otimes\eta_{H_m})=S_{H_m}$ yield $(g\circ\Lambda_{l,m})\circ(\lambda_m\circ S_{H_m})$.
\item On the second expression, naturality of $c$ on $\lambda_m:H_m\to\one$ gives $(\lambda_m\otimes\id_{H_m})\circ c_{H_m,H_m}=\id_{H_m}\otimes\lambda_m$ (as $\one$ braids trivially), and $(\lambda_m\otimes\id_{H_m})\circ\Delta_{H_m}\circ\Lambda_{l,m}=\eta_{H_m}\circ\lambda_m\circ\Lambda_{l,m}=\eta_{H_m}$, yielding $g\circ\mu_{H_m}\circ(\id_{H_m}\otimes\eta_{H_m})=g$.
\end{itemize}
Hence $g=(g\circ\Lambda_{l,m})\circ(\lambda_m\circ S_{H_m})$ for every such $g$. Specializing to $X=\one$ and $g=\lambda_m$ (with $\lambda_m\circ\Lambda_{l,m}=\id_\one$) gives $\lambda_m=\lambda_m\circ S_{H_m}$, whose dual is $S_B\circ d_m=d_m$, proving~(3). Substituting $\lambda_m\circ S_{H_m}=\lambda_m$ back gives $g=(g\circ\Lambda_{l,m})\circ\lambda_m$, and dualizing gives $f=d_m\circ(f^\vee\circ\Lambda_{l,m})^\vee$, so $f$ factors through $\im(d_m)$. Conversely $\mu_B\circ(\iota_I\otimes d_m)=d_m\circ\eps_B|_I=0$, so $\im(d_m)=\Ann_B(I)$, proving~(2).
\end{proof}

\begin{proof}[Proof of \textup{(1) $\Rightarrow$ (2) $\Leftrightarrow$ (3)} in Theorem~\ref{thm:criterion}]
Attach the discs for $a$ and $bab^{-1}$ to the rose, wedging on a fixed $S^2$ if desired. Map the outer annulus of the source disc to $L$ by a free homotopy between these loops. With paths concatenated from left to right, the ray from the outer to the inner boundary follows $b^{-1}$. The boundary relation is $a b^{-1}= b^{-1}(bab^{-1})$. Indeed, cutting the annulus along the ray gives a disc whose boundary word is null, hence the required annulus map exists. Use the target characteristic map on the remaining inner disc, preserving orientation. This defines $f$ fixing $L$. The reversed homotopy gives an inverse up to homotopy relative to $L$, since an annulus homotopy followed by its reverse contracts relative to the ends. Lifting the ray translates the target disc by $\bar b^{-1}$, so the relative matrix is $(\bar b^{-1})$ and the torsion is zero by the cone computation in Section~\ref{sec:change}. Thus (1) implies (2).

Next examine $(2)\Leftrightarrow(3)$. In $\Rep_{F(a,b)}=A\otimes A$ (with the first tensor factor representing $a$ and the second representing $b$), $D(a)=d\otimes\eta_A$, whereas $D(bab^{-1})$ is the pullback of $d$ along conjugation $(x,y)\mapsto yxy^{-1}$ on $G\times G$. Precompose both word maps with the natural bijection $(x,y)\mapsto(xy,y)$ on $G(R)^2$ for every $R\in\CAlg(\C)$, whose inverse is $(x,y)\mapsto(xy^{-1},y)$. The two maps become $xy$ and $yx$. Thus equality of the original pullbacks is equivalent to $\Delta_A\circ d=c_{A,A}\circ\Delta_A\circ d$. Dualizing to $H=A^\vee$ (where $\Delta_A^\vee=\mu_H$), condition~(2) holds exactly when $\lambda=d^\vee$ is a symmetric trace on $H$, that is,
\[
\lambda\circ\mu_H = \lambda\circ\mu_H\circ c_{H,H} : H\otimes H\longrightarrow\one .
\]
Assume this trace identity, and let $\Lambda_l:\one\to H$ be the left integral element with $\lambda\circ\Lambda_l=\id_\one$ from the proof of Lemma~\ref{lem:annihilator-line}. Consider $\psi:=\mu_H\circ(\Lambda_l\otimes\id_H):H\to H$. By associativity of $\mu_H$ and left invariance $\mu_H\circ(\id_H\otimes\Lambda_l)=\Lambda_l\circ\eps_H$, we have $\mu_H\circ(\id_H\otimes\psi)=\mu_H\circ(\mu_H\otimes\id_H)\circ(\id_H\otimes\Lambda_l\otimes\id_H)=\mu_H\circ(\Lambda_l\otimes\id_H)\circ(\eps_H\otimes\id_H)=\psi\circ(\eps_H\otimes\id_H)$. Thus $\psi:H\to H$ is a left integral element of $H$ with source $H$, so by universality of $\Lambda_l:\one\to H$~\cite[Proposition~3.1]{BespalovKerlerLyubashenkoTuraev2000} it factors uniquely as $\psi=\Lambda_l\circ\kappa$ for $\kappa=\lambda\circ\psi:H\to\one$. Using the trace identity on $\lambda$,
\begin{align*}
\kappa &= \lambda\circ\mu_H\circ(\Lambda_l\otimes\id_H)
= \lambda\circ\mu_H\circ c_{H,H}\circ(\Lambda_l\otimes\id_H) \\
&= \lambda\circ\mu_H\circ(\id_H\otimes\Lambda_l)
= \lambda\circ\Lambda_l\circ\eps_H = \eps_H,
\end{align*}
whence $\mu_H\circ(\Lambda_l\otimes\id_H)=\Lambda_l\circ\eps_H$, so $\Lambda=\Lambda_l$ is two-sided and~(3) holds.

Conversely, assume~(3). Since $H$ is cocommutative and $(\lambda,\Lambda)$ is a normalized two-sided integral pair on $H$, Bobtcheva~\cite[Proposition~3.7, relations~(i4)--(i6)]{Bobtcheva2026} derives $S_H\circ\Lambda=\Lambda$, $\lambda\circ S_H=\lambda$, and the trace identity $\lambda\circ\mu_H=\lambda\circ\mu_H\circ c_{H,H}$, which dualizes back to~(2). Finally, dualizing $\Lambda:\one\to H=A^\vee$ to $L=\Lambda^\vee:A\to\one$ translates $\mu_H\circ(\id_H\otimes\Lambda)=\Lambda\circ\eps_H=\mu_H\circ(\Lambda\otimes\id_H)$ and $\lambda\circ\Lambda=\id_\one$ directly into~\eqref{eq:two-sided-functional}. The implication $(3)\Rightarrow(1)$ will follow from Theorem~\ref{thm:change} in Section~\ref{sec:change}.
\end{proof}

\subsection*{The characteristic-three counterexample and its scope}

\begin{example}[Failure under ambient unimodularity alone: $G=\alpha_3\rtimes C_4$]\label{ex:alpha3-c4}
Let $k$ be a field of characteristic $3$ containing a primitive fourth root of unity $\zeta\in k^\times$ ($\zeta^2=-1$), and take $\C=\VecCat_k$. Define the $12$-dimensional commutative $k$-algebra
\[
A = \prod_{i\in\Z/4\Z} A_i,
\qquad
A_i = e_i\,k[t]/(t^3),
\]
with orthogonal primitive idempotents $e_0,e_1,e_2,e_3$ ($\sum_{i\in\Z/4\Z} e_i=1_A$) and basis $\{e_i t^n\mid i\in\Z/4\Z,\ n\in\{0,1,2\}\}$. For disconnected test algebras all point formulas are read on the idempotent pieces where the discrete indices are constant. Equip $A$ with the Hopf algebra structure representing the semidirect product $G=\alpha_3\rtimes C_4$, where $\alpha_3(R)=\{u\in R\mid u^3=0\}$ is the additive Frobenius kernel (closed under addition since $(u+v)^3=u^3+v^3$ in characteristic~$3$) and $i\in\Z/4\Z$ acts on $\alpha_3$ by multiplication by $\zeta^i$, so $(u,i)(v,j)=(u+\zeta^i v,i+j)$ with unit $(0,0)$ and inverse $(u,i)^{-1}=(-\zeta^{-i}u,-i)$:
\begin{equation}\label{eq:alpha3-coproduct}
\begin{aligned}
\Delta_A(e_i t^n) &= \sum_{g+h=i}\sum_{r=0}^n \binom{n}{r}\zeta^{g(n-r)}(e_g t^r)\otimes(e_h t^{n-r}), \\
\eps_A(e_i t^n) &= \delta_{i,0}\delta_{n,0}, \qquad S_A(e_i t^n) = (-\zeta^i)^n e_{-i} t^n .
\end{aligned}
\end{equation}
Coassociativity, the counit axioms, and the antipode identity follow immediately from associativity and inversion of the semidirect group law.

Choose $d=e_0 t^2\in A$. Then $d\ne 0$, $(e_i t^n)\cdot d=\delta_{i,0}\delta_{n,0}\,e_0 t^2=\eps_A(e_i t^n)d$, and $S_A(d)=(-1)^2 e_0 t^2=d$ (matching Lemma~\ref{lem:annihilator-line}\textup{(3)}). Now take $L=S^1_a\vee S^1_b$ (or $(S^1_a\vee S^1_b)\vee S^2$). For points $a=(u,i)$ and $b=(v,j)$, conjugation yields
\[
bab^{-1} = (v,j)(u,i)(-\zeta^{-j}v,-j) = \bigl(\zeta^j u + (1-\zeta^i)v,\ i\bigr).
\]
When $i\ne 0$, the second coordinate of $bab^{-1}$ remains $i\ne 0$, where $d=e_0 t^2$ vanishes; when $i=0$, $1-\zeta^0=0$, so $bab^{-1}=(\zeta^j u,0)$ and $d(bab^{-1})=(\zeta^j u)^2=\zeta^{2j}u^2=(-1)^j u^2$. In $\Rep_{F(a,b)}=A\otimes A$, we therefore obtain
\begin{equation}\label{eq:alpha3-conjugation}
D(a) = e_0 t^2 \otimes \sum_{j\in\Z/4\Z} e_j
\;\ne\;
e_0 t^2 \otimes \sum_{j\in\Z/4\Z} (-1)^j e_j = D(bab^{-1}),
\end{equation}
since $1\ne -1$ in characteristic~$3$. Evaluating~\eqref{eq:alpha3-conjugation} on the representation $\rho:F(a,b)\to G(k[t]/(t^3))$ defined by $\rho(a)=(t,0)$ and $\rho(b)=(0,1)$ gives $D(a)(\rho)=t^2$ versus $D(bab^{-1})(\rho)=-t^2$. By contrast, for every field extension $K/k$, $\alpha_3(K)=\{0\}$, so every $K$-valued point sends both $D(a)$ and $D(bab^{-1})$ to $0$.

To inspect $H=A^\vee$ directly, let $L:A\to k$ be a linear functional. Imposing either $(\id_A\otimes L)\Delta_A=\eta_A\circ L$ or $(L\otimes\id_A)\Delta_A=\eta_A\circ L$ in~\eqref{eq:alpha3-coproduct} forces $L(e_i t^0)=L(e_i t^1)=0$ for all $i\in\Z/4\Z$ (from the coefficients of $e_g t^1$ at $n=1,2$, as $2\zeta^g\ne 0$). Writing $c_i=[t^2]f_i$ for $f=(f_i)_{i\in\Z/4\Z}\in A$, the $t^0$-terms at $n=2$ determine unique functionals normalized by $L(d)=1$ on each side:
\begin{equation}\label{eq:left-right-forms}
L_{\mathrm{left}}(f) = \sum_{i\in\Z/4\Z} (-1)^i c_i,
\qquad
L_{\mathrm{right}}(f) = \sum_{i\in\Z/4\Z} c_i .
\end{equation}
Here $(\id_A\otimes L_{\mathrm{left}})\Delta_A=\eta_A\circ L_{\mathrm{left}}$ (left integral element of $H$, invariant under left translation $f\mapsto ((w,h)\mapsto f((v,g)(w,h)))$, which shifts $h\mapsto g+h$ and scales $[w^2]$ by $\zeta^{2g}=(-1)^g$) and $(L_{\mathrm{right}}\otimes\id_A)\Delta_A=\eta_A\circ L_{\mathrm{right}}$ (right integral element of $H$, invariant under right translation, which shifts components without scaling $[u^2]$). Because $\operatorname{char} k=3$, the lines $k\cdot L_{\mathrm{left}}$ and $k\cdot L_{\mathrm{right}}$ are distinct (hence intersect in $\{0\}$), and $L_{\mathrm{right}}\circ S_A=L_{\mathrm{left}}$ by~\eqref{eq:alpha3-coproduct}. This proves Proposition~\ref{prop:ambient-counterexample}.
\end{example}

\begin{remark}[Antecedents and exact scope of Example~\ref{ex:alpha3-c4}]\label{rem:example-scope}
Compare Hashimoto~\cite[Lemma~2.13 and Example~3.9]{Hashimoto2023}, who relates unimodularity, the Knop character, and symmetry of $k[G]^\vee$ for finite group schemes and constructs a semidirect product of $\alpha_p$ with a diagonal group of \emph{prime} order $\ell\nmid p(p-1)$; our order-$4$ cyclic action in characteristic~$3$ lies outside prime order $\ell$ and is computed directly from~\eqref{eq:alpha3-coproduct}. Four scope boundaries of Example~\ref{ex:alpha3-c4} are essential:
\begin{enumerate}
\item It refutes relative simple-homotopy invariance of $D(u)$ \emph{only} when unimodularity is assumed solely for the ambient symmetric tensor category $\C$ together with a unit-source delta $d:\one\to A$ (even with $S_A(d)=d$), omitting two-sidedness of the dual integral element $\Lambda:\one\to H$.
\item It does \emph{not} define a symmetric monoidal functor $\twoCW\to\VecCat_k$, because Bobtcheva's generating axioms~\cite[Definitions~3.5--3.6]{Bobtcheva2026} require the normalized two-sided condition~\eqref{eq:two-sided-functional}, which~\eqref{eq:left-right-forms} violates; thus Corollary~\ref{cor:functors} is unaffected.
\item It does \emph{not} arise as the canonical end $E=\int_{X\in\VecCat_k} X\otimes X^\vee$ of $\VecCat_k$ (which is $\one=k$, as natural endomorphisms of $\id_{\VecCat_k}$ are scalar), so it does not conflict with Proposition~\ref{prop:canonical-end}.
\item The discrepancy $D(a)\ne D(bab^{-1})$ lives strictly in the nilpotent scheme structure of $\Rep_{F(a,b)}$ and is invisible if one evaluates only on field-valued homomorphisms $\Pi\to G(K)$.
\end{enumerate}
\end{remark}

\section{The local augmentation summand and the matrix character}\label{sec:character}

Fix $m\ge 1$, and retain $B=A^{\otimes m}$, $I=\ker\eps_B$, and $d_m=d^{\otimes m}:\one\hookrightarrow B$. Even in $\VecCat_k$, the augmentation ideal $I$ of a finite group scheme need not be nilpotent (for example, when $G$ has nontrivial \'etale quotient). We first split off the local identity block of $B$ inside an arbitrary finite symmetric tensor category $\C$ over any field $k$.

\begin{lemma}[Canonical local idempotent and top augmentation power]\label{lem:local}
There exists a unique idempotent morphism $e:\one\to B$ (satisfying $\mu_B\circ(e\otimes e)=e$) such that $\eps_B\circ e=\id_\one$ and the ideal $eI:=\im(\mu_B\circ(e\otimes\iota_I))$ is nilpotent. Moreover, $eB\ne 0$, and if $T\ge 0$ is the largest integer with $eI^T\ne 0$ (using $I^0=B$), then
\[
eI^T = \im(d_m) \cong \one
\qquad\text{and}\qquad
eI^{T+1} = 0 .
\]
\end{lemma}

\begin{proof}
Because $B$ is commutative and has finite length in $\C$, the sum of any two nilpotent ideals $K_1,K_2\subseteq B$ ($K_1^{r_1}=0$, $K_2^{r_2}=0$) satisfies $(K_1+K_2)^{r_1+r_2-1}=0$, so the ascending chain condition yields a unique largest nilpotent ideal $P\subseteq B$ ($P^{r_0}=0$). In the quotient commutative algebra $\overline{B}=B/P$, any nilpotent ideal $K/P$ satisfies $K^r\subseteq P$, hence $K^{r r_0}\subseteq P^{r_0}=0$ and $K\subseteq P$; thus $\overline{B}$ has no nonzero nilpotent ideals. By Coulembier, Stroi\'nski, and Zorman~\cite[Theorem~7.1, \textup{(iii)$\Rightarrow$(iv)}]{CoulembierStroinskiZorman2026} (which holds over arbitrary fields $k$ with $\End_{\C}(\one)=k$), $\overline{B}\cong\prod_{j=1}^s S_j$ is a finite direct product of simple algebra objects $S_j\ne 0$ in $\C$.

Since $\eps_B:B\to\one$ is an algebra epimorphism ($\eps_B\circ\eta_B=\id_\one$) and $\one$ is simple with $\one^{r_0}=\one\ne 0$, the nilpotent ideal $\eps_B(P)\subseteq\one$ must vanish, so $P\subseteq I$ and $\eps_B$ factors through an algebra epimorphism $\overline{\eps}:\prod_{j=1}^s S_j\twoheadrightarrow\one$. The component units $\bar{e}_j:\one\to S_j\hookrightarrow\overline{B}$ satisfy $\bar{e}_j^2=\bar{e}_j$, $\bar{e}_j\bar{e}_l=0$ ($j\ne l$), and $\sum_{j=1}^s \bar{e}_j=\eta_{\overline{B}}$, so the scalars $c_j:=\overline{\eps}\circ\bar{e}_j\in\End_{\C}(\one)=k$ are orthogonal idempotents in the field $k$ summing to $1$. Hence exactly one index $j_0$ has $c_{j_0}=1$ and $c_j=0$ for $j\ne j_0$. Then $\overline{\eps}|_{S_j}=0$ for $j\ne j_0$, while $\ker(\overline{\eps}|_{S_{j_0}})\subsetneq S_{j_0}$ is a proper ideal of the simple algebra $S_{j_0}$ (since $\overline{\eps}\circ\bar{e}_{j_0}=\id_\one\ne 0$) and therefore vanishes; thus $\overline{\eps}|_{S_{j_0}}:S_{j_0}\xrightarrow{\sim}\one$ is an isomorphism, and $\ker\overline{\eps}=\bigoplus_{j\ne j_0} S_j$.

Let $J\subseteq B$ be the preimage in $B$ of the factor $S_{j_0}$ (i.e., $J/P=S_{j_0}$, while $I/P=\ker\overline{\eps}=\bigoplus_{j\ne j_0} S_j$). Then $I+J=B$ and $(I/P)(J/P)=0$ in $B/P$, so $IJ\subseteq P$. Choose $q\ge\max(1,r_0)$. By commutativity and exactness of $\otimes$, $I^q J^q=(IJ)^q\subseteq P^q=0$, while expanding $B=B^{2q-1}=(I+J)^{2q-1}\subseteq I^q+J^q$ gives $I^q+J^q=B$. Let $K=I^q\cap J^q\hookrightarrow B$. Tensoring the epimorphism $I^q\oplus J^q\twoheadrightarrow B$ with $\id_K$ yields an epimorphism $(I^q\otimes K)\oplus(J^q\otimes K)\twoheadrightarrow B\otimes K$ on which $\mu_B$ vanishes because $\mu_B(I^q\otimes K)\subseteq I^q J^q=0$ and $\mu_B(J^q\otimes K)\subseteq J^q I^q=0$. Precomposing $\mu_B|_{B\otimes K}=0$ with $\eta_B\otimes\id_K:\one\otimes K\to B\otimes K$ gives $\iota_K=0$, so $I^q\cap J^q=0$ and $B=J^q\oplus I^q$ as ideals.

Decompose $\eta_B=e+e'$ along $B=J^q\oplus I^q$, with $e:\one\to J^q\hookrightarrow B$ and $e':\one\to I^q\hookrightarrow B$. Since $\mu_B(J^q\otimes I^q)\subseteq J^q\cap I^q=0$, we have $\mu_B(e\otimes e')=0=\mu_B(e'\otimes e)$, whence $e=\mu_B(\eta_B\otimes e)=\mu_B(e\otimes e)$ is an idempotent. Because $e'$ factors through $I^q\subseteq I=\ker\eps_B$, $\eps_B\circ e=\eps_B\circ(e+e')=\id_\one$ (so $eB=J^q\ne 0$), and multiplication by $e$ projects $B=J^q\oplus I^q$ onto $J^q$ with kernel $I^q$, giving $(eI)^q=eI^q=0$. If $e_1:\one\to B$ is any other idempotent with $\eps_B\circ e_1=\id_\one$ and $(e_1 I)^{q_1}=0$, then $\eta_B-e_1$ factors through $I$, so $e(\eta_B-e_1)$ is an idempotent factoring through $eI$ and hence equals $(e(\eta_B-e_1))^q=0$; symmetrically $e_1(\eta_B-e)=0$, proving $e=ee_1=e_1$.

Finally, let $T\ge 0$ be maximal with $eI^T\ne 0$ (which exists since $eI^0=eB\ne 0$ and $eI^q=0$). Because $eI^{T+1}=0$ and $(1-e)eI^T=e'eI^T=0$, multiplication by $I=(e+e')I$ annihilates $eI^T$. Thus $eI^T$ is a nonzero subobject of $\Ann_B(I)=\im(d_m)\cong\one$ (Lemma~\ref{lem:annihilator-line}\textup{(2)}). Simplicity of $\one$ forces $eI^T=\im(d_m)$ (note also directly that $e'd_m=0$ because $e'$ factors through $I^q\subseteq I$ and $q\ge 1$).
\end{proof}

Now let $R\in\CAlg(\C)$ be a parameter commutative algebra object. A morphism of $R$-schemes $S:G_R^m\to G_R^m$ fixing the identity section $1_{G_R^m}$ corresponds to an $R$-algebra endomorphism
\[
S^* : R\otimes B \longrightarrow R\otimes B
\]
preserving the $R$-augmentation $\id_R\otimes\eps_B:R\otimes B\to R\otimes\one\cong R$, equivalently $S^*(K)\subseteq K$ for $K:=\ker(\id_R\otimes\eps_B)=R\otimes I$. Write $\tilde{e}:=\eta_R\otimes e:\one\to R\otimes B$ (acting by $\id_R\otimes\mu_B(e\otimes\id_B)$ on $R\otimes B$). Because $(\id_R\otimes\eps_B)\circ S^*(\tilde{e})=(\id_R\otimes\eps_B)(\tilde{e})=\eta_R$, the difference $1_{R\otimes B}-S^*(\tilde{e})$ factors through $K$, so $\tilde{e}(1_{R\otimes B}-S^*(\tilde{e}))$ is an idempotent factoring through $\tilde{e}K=R\otimes eI$. Since $(\tilde{e}K)^{T+1}=R\otimes eI^{T+1}=0$, this idempotent vanishes, giving
\begin{equation}\label{eq:idempotent-absorb}
\tilde{e}\cdot S^*(\tilde{e}) = \tilde{e} .
\end{equation}
Furthermore, $S^*(K^T)\subseteq K^T$ (with $K^0=R\otimes B$), so $\tilde{e}\,S^*(\eta_R\otimes d_m):\one\to R\otimes B$ factors through $\tilde{e}K^T=R\otimes eI^T=R\otimes\im(d_m)\xleftarrow[\sim]{\id_R\otimes d_m} R\otimes\one\cong R$ by Lemma~\ref{lem:local}. Consequently there is a unique global invariant $\chi_R(S)\in |R|=\Hom_{\C}(\one,R)$ such that
\begin{equation}\label{eq:socle}
\tilde{e}\,S^*(\eta_R\otimes d_m) = \chi_R(S)\otimes d_m
\qquad\text{in } \Hom_{\C}(\one,R\otimes B).
\end{equation}

\begin{lemma}[Properties of the local top-power coefficient]\label{lem:coef}
The invariant $\chi_R(S)\in |R|$ defined by~\eqref{eq:socle} satisfies:
\begin{enumerate}
\item \emph{Naturality:} for every morphism $\varphi:R\to R'$ in $\CAlg(\C)$ with base-changed substitution $S_{R'}$, one has $\varphi\circ\chi_R(S)=\chi_{R'}(S_{R'})\in |R'|$.
\item \emph{Multiplicativity:} for two identity-preserving $R$-substitutions $S_1,S_2:G_R^m\to G_R^m$, one has $\chi_R(S_1\circ S_2)=\chi_R(S_1)\cdot\chi_R(S_2)$ in $|R|$.
\item \emph{First-order dependence:} if $S_1^*,S_2^*:R\otimes B\to R\otimes B$ induce the same morphism on $K/K^2$, then $\chi_R(S_1)=\chi_R(S_2)$.
\item \emph{Block multiplicativity:} for $S=S_1\times S_2$ on $G_R^m\times_R G_R^n$ ($m,n\ge 1$), one has $\chi_R(S_1\times S_2)=\chi_R(S_1)\cdot\chi_R(S_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Applying $\varphi\otimes\id_B:R\otimes B\to R'\otimes B$ to~\eqref{eq:socle} proves~(1). For~(2), contravariance gives $(S_1\circ S_2)^*=S_2^*\circ S_1^*$. Decompose $S_1^*(\eta_R\otimes d_m)=\tilde{e}S_1^*(\eta_R\otimes d_m)+(1-\tilde{e})S_1^*(\eta_R\otimes d_m)$. By~\eqref{eq:idempotent-absorb} applied to $S_2^*$, $\tilde{e}\cdot S_2^*(1-\tilde{e})=\tilde{e}-\tilde{e}S_2^*(\tilde{e})=0$, so $\tilde{e}S_2^*$ kills the second term. On the first term, $\tilde{e}S_1^*(\eta_R\otimes d_m)=(\chi_R(S_1)\otimes\eta_B)\cdot(\eta_R\otimes d_m)$, so $R$-linearity of $S_2^*$ and commutativity of $|R|$ yield
\[
\tilde{e}\,(S_2^*\circ S_1^*)(\eta_R\otimes d_m)
= (\chi_R(S_1)\otimes\eta_B)\cdot\tilde{e}\,S_2^*(\eta_R\otimes d_m)
= \bigl(\chi_R(S_1)\cdot\chi_R(S_2)\bigr)\otimes d_m,
\]
proving~(2).

For~(3), suppose $(S_1^*-S_2^*)|_K:K\to K$ factors as $\iota_{K^2}\circ\delta$ through $K^2\hookrightarrow K$. If $T=0$, Lemma~\ref{lem:local} gives $eB=\im(d_m)\cong\one$, so $d_m=c_0 e$ for some $c_0\in k^\times$, and~\eqref{eq:idempotent-absorb} yields $\tilde{e}S_i^*(\eta_R\otimes c_0 e)=c_0\tilde{e}S_i^*(\tilde{e})=c_0\tilde{e}=\eta_R\otimes d_m$, whence $\chi_R(S_1)=1=\chi_R(S_2)$. If $T\ge 1$, use tensor products of $R$-modules, formed by coequalizing their two actions. Since $K=R\otimes I$ is free on $I$, $K^{\otimes_R T}\cong R\otimes I^{\otimes T}$ and $K^T=R\otimes I^T$. Let $\mu_K^{(T)}:K^{\otimes_R T}\twoheadrightarrow K^T$ be the $T$-fold $R$-multiplication epimorphism. Because $S_1^*,S_2^*$ are $R$-algebra morphisms, $(S_1^*-S_2^*)|_{K^T}\circ\mu_K^{(T)}$ telescopes as $\sum_{r=1}^T \mu_{R\otimes B}^{(T)}\circ\bigl((S_1^*|_K)^{\otimes_R(r-1)}\otimes_R(\iota_{K^2}\circ\delta)\otimes_R(S_2^*|_K)^{\otimes_R(T-r)}\bigr)$, each summand of which maps into $K^{T+1}$. Since $\mu_K^{(T)}$ is an epimorphism (requiring no lift of $\eta_R\otimes d_m$ to $K^{\otimes_R T}$), $(S_1^*-S_2^*)|_{K^T}:K^T\to K^T$ factors through $K^{T+1}$. Precomposing with $\eta_R\otimes d_m:\one\to R\otimes eI^T\subseteq K^T$ and multiplying by $\tilde{e}$ annihilates $\tilde{e}K^{T+1}=R\otimes eI^{T+1}=0$, giving $\tilde{e}S_1^*(\eta_R\otimes d_m)=\tilde{e}S_2^*(\eta_R\otimes d_m)$ and $\chi_R(S_1)=\chi_R(S_2)$.

For~(4), on $B_{m+n}=B_m\otimes B_n$ the augmentation ideal is $I_{m+n}=I_m\otimes B_n+B_m\otimes I_n$. If $e_m I_m^{q_m}=0$ and $e_n I_n^{q_n}=0$, then $e_m\otimes e_n$ is an idempotent of augmentation $1$ killing $I_{m+n}^{q_m+q_n-1}$, so $e_{m+n}=e_m\otimes e_n$ by uniqueness in Lemma~\ref{lem:local}. Multiply the two instances of~\eqref{eq:socle} in $R\otimes B_m\otimes B_n$ using the factor inclusions. Since $d_{m+n}=d_m\otimes d_n$, uniqueness gives~(4).
\end{proof}

Now let $\Gamma$ be any finitely presented group, and set $R=\Rep_\Gamma$ with universal homomorphism $\rho_\Gamma:\Gamma\to G(R)$. For any matrix $M=(M_{ij})\in M_m(\Z\Gamma)$ ($m\ge 1$) with entries $M_{ij}=\sum_{g\in\Gamma} m_{ij,g} g$, choose a formal substitution $S_M:G_R^m\to G_R^m$ whose $i$-th component in the universal coordinate variables $h=(h_1,\ldots,h_m)\in G(R\otimes B)^m$ is a product (in any chosen order) of conjugates $\rho_\Gamma(g)h_j^{\pm 1}\rho_\Gamma(g)^{-1}$ in which the signed multiplicity of $\rho_\Gamma(g)h_j^{\pm 1}\rho_\Gamma(g)^{-1}$ equals $m_{ij,g}$. Setting $h=(1,\ldots,1)$ collapses every factor to $1$, so $S_M$ fixes $1_{G_R^m}$.

\begin{proposition}[Internal $K_1$ and Whitehead characters]\label{prop:matrix}
Let $\Gamma$ be a finitely presented group and $R=\Rep_\Gamma$.
\begin{enumerate}
\item For each $m\ge 1$ and $M\in M_m(\Z\Gamma)$, the element $\chi_R(S_M)\in |R|$ is independent of the factor ordering chosen in $S_M$, and $M\mapsto\chi_R(S_M)$ is a multiplicative monoid homomorphism $M_m(\Z\Gamma)\to |R|$ sending $I_m\mapsto 1$ and satisfying $\chi_R(S_{M\oplus I_n})=\chi_R(S_M)$.
\item Restricting to invertible matrices $\GL_m(\Z\Gamma)$ across all $m\ge 1$ induces a group homomorphism
\[
\theta_{\Gamma,G} : K_1(\Z\Gamma) \longrightarrow |\Rep_\Gamma|^\times
\]
satisfying $\theta_{\Gamma,G}([-1])=1$.
\item Under Theorem~\ref{thm:criterion}\textup{(3)}, $\theta_{\Gamma,G}$ kills $[\pm g]$ for every $g\in\Gamma$ and therefore factors through a character (still denoted $\theta_{\Gamma,G}$)
\[
\theta_{\Gamma,G} : \Wh(\Gamma) \longrightarrow |\Rep_\Gamma|^\times .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Consider the commutative $R$-algebra $Q=(R\otimes B)/K^2$ with projection $p:Q\twoheadrightarrow (R\otimes B)/K\cong R$ of square-zero kernel $\bar{K}=K/K^2$. An element $\varphi\in G(Q)=\CAlg(\C)(A,Q)$ lies in $\mathcal{K}:=\ker(G(p):G(Q)\to G(R))$ if and only if $(\varphi-\eta_Q\circ\eps_A)|_{I_1}:I_1\to Q$ lands in $\bar{K}$ ($I_1=\ker\eps_A$), and this restriction $\delta_\varphi\in\Hom_{\C}(I_1,\bar{K})$ determines $\varphi$ uniquely because $A=\one\cdot\eta_A\oplus I_1$. Splitting $A=\one\cdot\eta_A\oplus I_1$ in both legs of $A\otimes A$ shows that $(\Delta_A-\id_A\otimes\eta_A-\eta_A\otimes\id_A)(I_1)\subseteq I_1\otimes I_1$. Since $\mu_Q(\bar{K}\otimes\bar{K})=\bar{K}^2=0$, multiplying $\varphi_1,\varphi_2\in\mathcal{K}$ in $G(Q)$ gives $\delta_{\varphi_1\varphi_2}=\delta_{\varphi_1}+\delta_{\varphi_2}$ and $\delta_{\varphi^{-1}}=-\delta_\varphi$. Thus $\mathcal{K}$ is an abelian normal subgroup of $G(Q)$ on which left conjugation $g\bullet\varphi:=\rho_\Gamma(g)\varphi\rho_\Gamma(g)^{-1}$ ($g\in\Gamma$, viewed in $G(Q)$ via $R\to Q$) makes $\mathcal{K}$ a left $\Z\Gamma$-module.

Two identity-preserving $R$-substitutions $S_1,S_2:G_R^m\to G_R^m$ induce the same morphism $K/K^2\to K/K^2$ if and only if $q_{K^2}\circ S_1^*=q_{K^2}\circ S_2^*:R\otimes B\to Q$, i.e., $S_1$ and $S_2$ yield the same tuple in $\mathcal{K}^m\subseteq G(Q)^m$. Writing $\bar{h}_1,\ldots,\bar{h}_m\in\mathcal{K}$ for the reductions of the universal coordinates, the $i$-th entry of $S_M(\bar{h})$ in the abelian $\Z\Gamma$-module $\mathcal{K}$ is $\sum_{j=1}^m M_{ij}\bullet\bar{h}_j$, independently of factor ordering. For $M,N\in M_m(\Z\Gamma)$, $(S_M\circ S_N)(\bar{h})_i=\sum_{j=1}^m M_{ij}\bullet(\sum_{l=1}^m N_{jl}\bullet\bar{h}_l)=\sum_{l=1}^m(MN)_{il}\bullet\bar{h}_l=S_{MN}(\bar{h})_i$. Lemma~\ref{lem:coef}\textup{(2)--(3)} therefore gives independence of factor order and $\chi_R(S_{MN})=\chi_R(S_M)\cdot\chi_R(S_N)$, while $\chi_R(S_{I_m})=\chi_R(\id)=1$ and Lemma~\ref{lem:coef}\textup{(4)} gives $\chi_R(S_{M\oplus I_n})=\chi_R(S_M)\cdot 1=\chi_R(S_M)$, proving~(1).

For~(2), if $M\in\GL_m(\Z\Gamma)$ then $\chi_R(S_M)\chi_R(S_{M^{-1}})=1$, so $\chi_R(S_M)\in |R|^\times$. Because $|R|^\times$ is abelian and $M\mapsto\chi_R(S_M)$ is invariant under block stabilization $-\oplus I_n$, it induces $\theta_{\Gamma,G}:K_1(\Z\Gamma)=\varinjlim_m\GL_m(\Z\Gamma)^{\ab}\to |R|^\times$. For $M=(-1)\in\GL_1(\Z\Gamma)$, $S_{(-1)}(h_1)=h_1^{-1}$ has pullback $\id_R\otimes S_A$, and Lemma~\ref{lem:annihilator-line}\textup{(3)} gives $S_A\circ d=d$, hence $\tilde{e}(\id_R\otimes S_A)(\eta_R\otimes d)=\tilde{e}(\eta_R\otimes d)=\eta_R\otimes d$ and $\theta_{\Gamma,G}([-1])=1$.

Finally, under Theorem~\ref{thm:criterion}\textup{(3)}, Section~\ref{sec:integrals} showed that conjugation $(x,y)\mapsto yxy^{-1}$ fixes $d$. For $M=(g)\in\GL_1(\Z\Gamma)$ ($g\in\Gamma$), $S_{(g)}(h_1)=\rho_\Gamma(g)h_1\rho_\Gamma(g)^{-1}$ pulls back $\eta_R\otimes d$ to $\eta_R\otimes d$, so $\tilde{e}S_{(g)}^*(\eta_R\otimes d)=\eta_R\otimes d$ and $\theta_{\Gamma,G}([g])=1$. Together with $\theta_{\Gamma,G}([-1])=1$, this kills $\{\pm g\mid g\in\Gamma\}$ and factors $\theta_{\Gamma,G}$ through $\Wh(\Gamma)$, proving~(3).
\end{proof}

\section{Changing attaching words and Whitehead torsion}\label{sec:change}

Let $L$ be a finite connected CW complex of dimension at most two with $\Pi=\pi_1(L,*)$, and let $u,v\in\Pi^m$ ($m\ge 0$) have the same normal closure $N=\ncl{u}_\Pi=\ncl{v}_\Pi$ with quotient $\Gamma=\Pi/N$ (finitely presented because $\Pi$ is finitely presented and $m$ is finite). Set $P_0=\Rep_\Pi$ and $R=\Rep_\Gamma$. Adding the relators $u_1,\ldots,u_m$ (or $v_1,\ldots,v_m$) to a finite presentation of $\Pi$ presents $\Gamma$, so the quotient homomorphism $q:\Pi\twoheadrightarrow\Gamma$ induces an algebra epimorphism $q_\pi:P_0\twoheadrightarrow R$ whose kernel $J_0=\ker q_\pi$ coincides both with the ideal $P_0\cdot u^*(I)$ generated by $\im(u^*|_I)$ and with $P_0\cdot v^*(I)$ (for $m=0$, $N=\{1\}$, $R=P_0$, and $J_0=0$).

Because $\mu_B\circ(\iota_I\otimes d_m)=0$ for $m\ge 1$, applying the algebra morphisms $u^*,v^*:B\to P_0$ shows that $\mu_{P_0}\circ(\iota_{J_0}\otimes D(u))=0=\mu_{P_0}\circ(\iota_{J_0}\otimes D(v))$, so both $D(u)$ and $D(v)$ factor through $\iota_{\Ann}:\Ann_{P_0}(J_0)\hookrightarrow P_0$ (trivially also for $m=0$, where $\Ann_{P_0}(0)=P_0$). Multiplication $\mu_{P_0}:P_0\otimes\Ann_{P_0}(J_0)\to P_0$ lands in $\Ann_{P_0}(J_0)$ and vanishes on $J_0\otimes\Ann_{P_0}(J_0)$; by exactness of $-\otimes\Ann_{P_0}(J_0)$, $(P_0\otimes\Ann_{P_0}(J_0))/\im(J_0\otimes\Ann_{P_0}(J_0))\cong(P_0/J_0)\otimes\Ann_{P_0}(J_0)=R\otimes\Ann_{P_0}(J_0)$, inducing a canonical $R$-module action $\alpha:R\otimes\Ann_{P_0}(J_0)\to\Ann_{P_0}(J_0)$ characterized by $\iota_{\Ann}\circ\alpha\circ(q_\pi\otimes\id_{\Ann})=\mu_{P_0}|_{P_0\otimes\Ann}$. For the underlying object $Y$ of a module we also write $|Y|=\Hom_{\C}(\one,Y)$. Thus every $r\in |R|$ acts on $y=\iota_{\Ann}\circ\tilde{y}$ ($\tilde{y}\in |\Ann_{P_0}(J_0)|$) via $r\cdot y:=\iota_{\Ann}\circ\alpha\circ(r\otimes\tilde{y})\in |P_0|$, without assuming that $r$ lifts to $|P_0|$, while $(q_\pi\circ\hat{r})\cdot y=\mu_{P_0}\circ(\hat{r}\otimes y)$ whenever $\hat{r}\in |P_0|$.

\begin{proof}[Proof of Theorem~\ref{thm:change} and completion of Theorem~\ref{thm:criterion}]
For $m=0$, $D(\emptyset)=1$, $\GL_0(\Z\Gamma)=\{I_0\}$ maps to $1\in K_1(\Z\Gamma)$, and $\theta_{\Gamma,G}(1)=1$, so~\eqref{eq:transform} is $1=1\cdot 1$. Assume now $m\ge 1$ and $[u_i]=\sum_{j=1}^m M_{ij}[v_j]$ in $N_{\ab}$ with $M=(M_{ij})\in\GL_m(\Z\Gamma)$, $M_{ij}=\sum_{g\in\Gamma} m_{ij,g}g$.

For each $g\in\Gamma$ occurring in $M$, choose a set-theoretic preimage $\tilde{g}\in\Pi$ ($q(\tilde{g})=g$), and form the word $\tilde{u}_i(h)$ in $\tilde{g}$ and formal variables $h_1,\ldots,h_m$ using the same factor order as in $S_M$. Evaluating at $h=v=(v_1,\ldots,v_m)\in N^m$ yields $\tilde{u}_i(v)\in N$ with $[\tilde{u}_i(v)]=\sum_{j=1}^m M_{ij}[v_j]=[u_i]$ in $N_{\ab}$, so $u_i=\tilde{u}_i(v)c_i$ for some $c_i\in [N,N]$. Because $N=\ncl{v_1,\ldots,v_m}_\Pi$, every factor entering the commutators in $c_i$ is a product of $\Pi$-conjugates $\pi_l v_{j_l}^{\pm 1}\pi_l^{-1}$ ($\pi_l\in\Pi$). Replacing each $v_j$ in those commutators by the formal variable $h_j$ produces commutator words $c_i(h)$ fixing $h=(1,\ldots,1)$ with $c_i(v)=c_i$. Evaluating $\tilde{g},\pi_l\in\Pi$ via the universal homomorphism $\rho_\Pi:\Pi\to G(P_0)$, the tuple $S=(\tilde{u}_1(h)c_1(h),\ldots,\tilde{u}_m(h)c_m(h))$ defines an identity-preserving $P_0$-substitution $S:G_{P_0}^m\to G_{P_0}^m$ satisfying two properties:
\begin{enumerate}
\item Specializing $h$ at $v\in G(P_0)^m$ via the $P_0$-algebra evaluation $\mathrm{ev}_v=\mu_{P_0}\circ(\id_{P_0}\otimes v^*):P_0\otimes B\to P_0$ gives $S(v)=u$, so $\mathrm{ev}_v\circ S^*=\mathrm{ev}_u$.
\item Base-changing $S$ along $q_\pi:P_0\twoheadrightarrow R$ yields an $R$-substitution $S_R:G_R^m\to G_R^m$ differing from $S_M$ solely by the commutator factors $c_i(h)$, which vanish in the abelian $\Gamma$-conjugation-invariant kernel $\mathcal{K}=\ker(G((R\otimes B)/K^2)\to G(R))$ of Proposition~\ref{prop:matrix}. Hence Lemma~\ref{lem:coef}\textup{(1),(3)} and Proposition~\ref{prop:matrix} give
\[
q_\pi\circ\chi_{P_0}(S) = \chi_R(S_R) = \chi_R(S_M) = \theta_{\Gamma,G}([M]) \in |R|^\times .
\]
\end{enumerate}
Now apply $\mathrm{ev}_v:P_0\otimes B\to P_0$ to~\eqref{eq:socle} over $P_0$, namely $(\eta_{P_0}\otimes e)S^*(\eta_{P_0}\otimes d_m)=\chi_{P_0}(S)\otimes d_m$. The left-hand side becomes $\mu_{P_0}\circ\bigl((v^*\circ e)\otimes D(u)\bigr)$; since $\eta_B-e$ factors through $I=\ker\eps_B$, $\eta_{P_0}-v^*\circ e=v^*\circ(\eta_B-e)$ factors through $v^*(I)\subseteq J_0$, which annihilates $D(u)\in |\Ann_{P_0}(J_0)|$, leaving $D(u)$. The right-hand side becomes $\mu_{P_0}\circ(\chi_{P_0}(S)\otimes D(v))=(q_\pi\circ\chi_{P_0}(S))\cdot D(v)=\theta_{\Gamma,G}([M])\cdot D(v)$, proving~\eqref{eq:transform}. Notice that invertibility of $M$ was required only over $\Z\Gamma$, with no lift to $\GL_m(\Z\Pi)$.

Next let $f:X_u\to X_v$ be a homotopy equivalence restricting to $\id_L$. The inclusions $\iota_u:L\hookrightarrow X_u$ and $\iota_v:L\hookrightarrow X_v$ satisfy $f\circ\iota_u=\iota_v$, and $f_*:\pi_1(X_u,*)\xrightarrow{\sim}\pi_1(X_v,*)$ is an isomorphism, forcing $\ncl{u}_\Pi=\ker(\iota_u)_*=\ker(\iota_v)_*=\ncl{v}_\Pi=:N$ and identifying both fundamental groups with $\Gamma=\Pi/N$ via $f_*=\id_\Gamma$. By relative cellular approximation (automatic without homotopy if the attaching maps land in $L^{(1)}$, since $\dim X_v\le 2$), take $f$ to be cellular relative to $L$. Let $p_u:(\widetilde{X}_u,\tilde{*}_u)\to(X_u,*)$ and $p_v:(\widetilde{X}_v,\tilde{*}_v)\to(X_v,*)$ be the universal covers, with points represented by endpoint-homotopy classes $[\alpha]$ of paths starting at $*$ and left deck action $\bar{g}\cdot[\alpha]:=[\sigma_g\cdot\alpha]$ for $\bar{g}=[\sigma_g]\in\Gamma$ ($g=[\sigma_g]\in\Pi$, $\sigma_g$ a loop in $L$ at $*$). Because $(\iota_u)_*:\Pi\twoheadrightarrow\Gamma$ is surjective with kernel $N$, $\widehat{L}:=p_u^{-1}(L)$ is the connected regular cover of $L$ corresponding to $N$, with deck group $\Gamma$ and inverse Hurewicz isomorphism $H_1(\widehat{L};\Z)\xrightarrow{\sim} N_{\ab}$. For $w=[\tau_w]\in N$, its lift $\tilde{\tau}_w$ at $\tilde{*}_u$ is a closed $1$-cycle representing $[w]$, and $\bar{g}\cdot\tilde{\tau}_w$ (based at $\bar{g}\cdot\tilde{*}_u$) is homologous in $C_1(\widehat{L};\Z)$ to $\tilde{\sigma}_g+(\bar{g}\cdot\tilde{\tau}_w)-\tilde{\sigma}_g$, which is the lift at $\tilde{*}_u$ of $\sigma_g\cdot\tau_w\cdot\sigma_g^{-1}$; thus left deck action on $H_1(\widehat{L};\Z)$ matches $\bar{g}\cdot [w]=[gwg^{-1}]$ on $N_{\ab}$.

Choose the canonical basepoint-preserving lifts $\tilde{e}^2_{u,i}:(D^2,1)\to(\widetilde{X}_u,\tilde{*}_u)$ and $\tilde{e}^2_{v,j}:(D^2,1)\to(\widetilde{X}_v,\tilde{*}_v)$ of the oriented attached $2$-cells. Because $X_u\setminus L$ and $X_v\setminus L$ consist solely of $2$-cells, the relative cellular chain complexes $C_*(\widetilde{X}_u,\widehat{L})$ and $C_*(\widetilde{X}_v,\widehat{L})$ are based free left $\Z\Gamma$-modules concentrated in degree~$2$, equal to $H_2(\widetilde{X}_u,\widehat{L};\Z)$ and $H_2(\widetilde{X}_v,\widehat{L};\Z)$, with connecting homomorphisms $\partial_u([\tilde{e}^2_{u,i}])=[u_i]$ and $\partial_v([\tilde{e}^2_{v,j}])=[v_j]$ in $N_{\ab}$. These connecting maps are surjective but may have kernels, for instance when an attached loop is constant. The unique basepoint-preserving lift $\tilde{f}:(\widetilde{X}_u,\tilde{*}_u)\to(\widetilde{X}_v,\tilde{*}_v)$ restricts over $L$ to the canonical $\Gamma$-equivariant homeomorphism $\widehat{L}_u\xrightarrow{\sim}\widehat{L}_v$ (inducing $\id_{N_{\ab}}$) and induces homology isomorphisms $H_*(\widetilde{X}_u;\Z)\xrightarrow{\sim} H_*(\widetilde{X}_v;\Z)$, so the Five Lemma makes $\tilde{f}_{\mathrm{rel}}:C_2(\widetilde{X}_u,\widehat{L})\to C_2(\widetilde{X}_v,\widehat{L})$ a $\Z\Gamma$-linear isomorphism. Writing $\tilde{f}_{\mathrm{rel}}([\tilde{e}^2_{u,i}])=\sum_{j=1}^m M_{ij}[\tilde{e}^2_{v,j}]$ with source cells indexing rows defines $M\in\GL_m(\Z\Gamma)$, and naturality $\partial_v\circ\tilde{f}_{\mathrm{rel}}=\partial_u$ gives $[u_i]=\sum_{j=1}^m M_{ij}[v_j]$ in $N_{\ab}$. Changing cell lifts or orientations multiplies rows or columns by $\pm\gamma$ ($\gamma\in\Gamma$), leaving $[M]\in\Wh(\Gamma)$ unchanged.

Finally, the inclusion of the common subcomplex $\widehat L$ on both sides induces a based short exact sequence of contractible free $\Z\Gamma$-chain mapping cones $\operatorname{cone}(\id_{C_*(\widehat{L})})\hookrightarrow\operatorname{cone}(\tilde{f}_*)\twoheadrightarrow\operatorname{cone}(\tilde{f}_{\mathrm{rel}})$. By based additivity~\cite[Lemma~6.7(1)]{KreckLueck2005} and the zero torsion of the identity chain map on the common cover, we have $\tau(f)=\tau(\operatorname{cone}(\tilde{f}_{\mathrm{rel}}))$. Because $C_*(\widetilde{X}_u,\widehat{L})$ and $C_*(\widetilde{X}_v,\widehat{L})$ sit in degree~$2$, $\operatorname{cone}(\tilde{f}_{\mathrm{rel}})$ is concentrated in degree~$3$ (odd, $C_3=C_2(\widetilde{X}_u,\widehat{L})$) and degree~$2$ (even, $C_2=C_2(\widetilde{X}_v,\widehat{L})$) with differential $\pm\tilde{f}_{\mathrm{rel}}$. Under the odd-to-even contraction isomorphism $(d+\gamma)_{\mathrm{odd}}:C_{\mathrm{odd}}\to C_{\mathrm{even}}$~\cite[(6.4), (6.6), and Definition~6.12]{KreckLueck2005}, $\tau(f)=[\pm M]=[M]\in\Wh(\Gamma)$. In particular, if $f$ is a simple homotopy equivalence ($\tau(f)=0$ by~\cite[Theorem~6.15(1)]{KreckLueck2005}) and Theorem~\ref{thm:criterion}\textup{(3)} holds, then $\theta_{\Gamma,G}([M])=1$ by Proposition~\ref{prop:matrix}\textup{(3)}, so $D(u)=D(v)$. This proves Theorem~\ref{thm:change} and $(3)\Rightarrow(1)$ of Theorem~\ref{thm:criterion}.
\end{proof}

Taking $M=I_m$ in Theorem~\ref{thm:change} before passing to $\Wh(\Gamma)$ yields a sharp unconditional invariance statement requiring no conjugation symmetry on $(A,d)$.

\begin{corollary}[Identity-matrix invariance for arbitrary identity deltas]\label{cor:identity-matrix}
Let $(\C,A,d)$ be any triple as in Definition~\ref{def:relator-product} (not assumed to satisfy Theorem~\ref{thm:criterion}\textup{(3)}). If $u,v\in\Pi^m$ have the same normal closure $N=\ncl{u}_\Pi=\ncl{v}_\Pi$ and $u_i v_i^{-1}\in [N,N]$ for all $1\le i\le m$, then $D(u)=D(v)$ in $|\Rep_\Pi|$.
\end{corollary}
\newpage
\begin{example}[Equal normal closures cannot be omitted: the $A_5$ control]\label{ex:a5-control}
In Corollary~\ref{cor:identity-matrix}, the condition $u_i v_i^{-1}\in [\ncl{v}_\Pi,\ncl{v}_\Pi]$ alone does not suffice without $\ncl{u}_\Pi=\ncl{v}_\Pi$. Take a finite $2$-complex $L$ presenting the alternating group $\Pi=A_5$, let $v=(c)$ consist of a single $3$-cycle $c=(1\,2\,3)\in A_5$, and let $u=(1)$. Because $A_5$ is simple and nonabelian, $\ncl{v}_\Pi=A_5=[A_5,A_5]$, so $uv^{-1}=c^{-1}\in [\ncl{v}_\Pi,\ncl{v}_\Pi]$; however, $\ncl{u}_\Pi=\{1\}\ne A_5$. Taking the constant finite group $G=A_5$ in $\VecCat_k$ with $d=e_1$ (which even satisfies Theorem~\ref{thm:criterion}\textup{(3)}) and evaluating at $\id_{A_5}\in\Hom(A_5,A_5)$ yields $D(u)(\id_{A_5})=d(1)=1\ne 0=d(c)=D(v)(\id_{A_5})$.

There is also a balanced example over the free group $F(x,y)$. Compare $(x^3y^{-5},x^3(xy)^{-2})$ with $(x,y)$. The first exponent matrix has rows $(3,-5),(1,-2)$ and determinant $-1$. Yet $x\mapsto(1\,2\,3)$, $y\mapsto(1\,3\,4\,2\,5)$ kills the first tuple since $xy$ maps to $(2\,5)(3\,4)$ (right factor applied first). The same constant group test gives $1$ for the first tuple and $0$ for the basis.
\end{example}

\begin{proposition}[Collapse on honest representations for Sadofschi Costa's relative pairs]\label{prop:sadofschi-costa}
Let $U(x,y)=xyx^{-1}y^{-1}xy^{-1}x^{-1}yx$, let $L$ be the presentation $2$-complex of
\[
\Pi = \bigl\langle a,b,c,d'\;\big|\; U(a,b)=b,\ U(c,d')=d'\bigr\rangle,
\]
and consider Sadofschi Costa's two attaching pairs $u=(abc^{-1},b(d')^{-1})$ and $v=(b,d')$ in $\Pi^2$~\cite[Theorem~A and Equations~(1)--(2)]{SadofschiCosta2026}. For every $(\C,A,d)$ as in Definition~\ref{def:relator-product}, one has $D(u)=D(v)$ in $|\Rep_\Pi|$.
\end{proposition}

\begin{proof}
By~\cite[Lemma~3.1]{SadofschiCosta2026} (and directly: since $U(x,1)=x$, killing $b$ and $d'$ in $\Pi$ gives $a=U(a,1)=1$ and $c=U(c,1)=1$, whereas killing $abc^{-1}$ and $b(d')^{-1}$ sets $d'=b$ and $c=ab$, turning $U(c,d')=d'$ into $b=U(ab,b)=U(a,b)b=b^2$, so $b=1$ and hence $a=c=d'=1$), both $u$ and $v$ normally generate $\Pi$. Thus $N=\Pi$ and $\Gamma=\Pi/N=1$. Because $U(x,y)$ has total $x$-exponent $1$ and total $y$-exponent $0$, the base relations $U(a,b)=b$ and $U(c,d')=d'$ abelianize to $[a]=[b]$ and $[c]=[d']$, so $\Pi_{\ab}=N_{\ab}\cong\Z^2$ has free $\Z$-basis $([b],[d'])$. In this basis,
\[
[abc^{-1}] = [a]+[b]-[c] = 2[b]-[d'],
\qquad
[b(d')^{-1}] = [b]-[d'],
\]
giving the matrix
\[
M = \begin{pmatrix} 2 & -1 \\ 1 & -1 \end{pmatrix}\in\GL_2(\Z)
\]
with determinant $-1$. The determinant identifies $K_1(\Z)$ with $\{\pm1\}$ by integer row reduction. Proposition~\ref{prop:matrix}\textup{(2)} kills the generator $[-1]$, so Theorem~\ref{thm:change} gives $D(u)=D(v)$ without a two-sided integral element on $H$.
\end{proof}

\begin{remark}\label{rem:sc-comparison}
The equality takes place on representations satisfying both relations of $L$. Sadofschi Costa uses a mod-two degree on $M_0=\mathrm{SO}(3)\times D^2\times S^1$ and its stabilized products with copies of $\mathrm{SU}(2)$~\cite[\S4, pp.~5--6, and Proposition~5.1]{SadofschiCosta2026}. The relation $U(c,d')=d'$ holds throughout, but $U(a,b)=b$ is imposed on the boundary and need not hold inside.

Even keeping the second relation, dropping the first can change our answer. In the additive identity component of $G_V$ from Example~\ref{ex:c5-f16} take independent pairs $z=(z_1,z_2)$, $w=(w_1,w_2)$ of square-zero variables over $\F_{16}$, with no other relations. Put $a=0$, $b=z$, and $c=d'=w$. Here $U(x,y)=x$. Both entries of $u$ equal $z+w$, so $D(u)=((z_1+w_1)(z_2+w_2))^2=0$, whereas $D(v)=z_1z_2w_1w_2\ne0$. This compares functions off the full representation scheme and makes no assertion about degrees.
\end{remark}

\section{Two-complex bordisms, closed evaluations, and the canonical end}\label{sec:bordisms}

We now deduce Corollary~\ref{cor:functors} from Theorem~\ref{thm:criterion} and Bobtcheva's presentation of $\twoCW$, and clarify how Beliakova and De Renzi's canonical end construction fits into this framework.

\begin{proof}[Proof of Corollary~\ref{cor:functors}]
Use Bobtcheva's standard representatives~\cite[Definition~1.4, Proposition~1.6, and \S1.5]{Bobtcheva2026}. A morphism $Y_p\to Y_q$ is represented by a one-vertex CW pair containing the oriented, enumerated rose $Y=Y_p\vee Y_q$ as a subcomplex. The boundary maps in Corollary~\ref{cor:functors} are these inclusions. The given equivalence thus fixes $Y$ after the specified identifications. If one begins with several vertices, the standardization of Proposition~1.6 slides cells and collapses a spanning tree of the $1$-skeleton relative to $Y$. Composing with these simple equivalences and their relative homotopy inverses preserves the hypothesis.

Relabel the remaining interior $1$-cells of $W_1$ and $W_2$ as disjoint lists $x=(x_1,\ldots,x_{k_1})$ and $y=(y_1,\ldots,y_{k_2})$. For each $1\le i\le k_2$, choose a based word $W_i(x,Y)$ representing $f_*^{-1}([y_i])\in\pi_1(W_1,*)$ and perform an elementary $2$-expansion on $W_1$ away from $Y$ adding the $1$-cell $y_i$ and a $2$-cell along $y_i W_i(x,Y)^{-1}$. Likewise, for each $1\le j\le k_1$, choose a based word $V_j(y,Y)$ representing $f_*([x_j])\in\pi_1(W_2,*)$ and expand $W_2$ away from $Y$ by adding $x_j$ and a $2$-cell along $x_j V_j(y,Y)^{-1}$. Denote the expanded complexes by $W'_1$ and $W'_2$. Both now share the identical one-vertex $1$-skeleton $L:=Y_p\vee(\bigvee_{j=1}^{k_1} S^1_{x_j})\vee(\bigvee_{i=1}^{k_2} S^1_{y_i})\vee Y_q$, an ordered rose of $n:=p+k_1+k_2+q$ circles, and retain their classes in $\twoCW$. Composing the collapse retraction $W'_1\to W_1$, $f:W_1\to W_2$, and the expansion inclusion $W_2\hookrightarrow W'_2$ gives a simple homotopy equivalence $g_0:W'_1\to W'_2$ fixing $Y$ pointwise and sending each interior petal of $L$ into the based homotopy class of that same petal in $\pi_1(W'_2,*)$. Homotoping $g_0|_L:L\to W'_2$ relative to $Y$ so that each interior petal maps identically onto itself, and extending the homotopy to $W'_1$ by the CW cofibration property of $L\hookrightarrow W'_1$, yields a simple homotopy equivalence $g:W'_1\to W'_2$ restricting to $\id_L$. Because $W'_1$ and $W'_2$ are homotopy equivalent with common $1$-skeleton $L$, $\chi(W'_1)=\chi(W'_2)$ forces $1-n+m_1=1-n+m_2$, so they have equally many attached $2$-cells $m:=m_1=m_2$, attached along tuples $u,v\in F_n^m$.

Use the coherence isomorphisms of $Z$ to identify the images of the roses with tensor powers, and the image of $Y_0$ with $\one$. By Bobtcheva~\cite[Theorems~A and~4.4]{Bobtcheva2026}, the strong symmetric monoidal functor $Z:\twoCW\to\C$ is determined by the cocommutative Hopf object $H=Z(S^1)$ equipped with a normalized two-sided integral pair $(\lambda,\Lambda)$ satisfying Theorem~\ref{thm:criterion}\textup{(3)}. Put $A=H^\vee$ and $d=\lambda^\vee:\one\to A$; since $\C$ is finite and symmetric, $A^\vee\cong H$ and $(A^{\otimes n})^\vee\cong H^{\otimes n}$. Because $\pi_1(L,*)=F_n$ has $\Rep_{F_n}=A^{\otimes n}$, Theorem~\ref{thm:criterion}\textup{(3)$\Rightarrow$(1)} gives $D(u)=D(v):\one\to A^{\otimes n}$, hence equal dual morphisms $D(u)^\vee=D(v)^\vee:H^{\otimes n}\to\one$. Under duality, diagonal variable sharing in $u^*:A^{\otimes m}\to A^{\otimes n}$ dualizes to iterated comultiplication on $H$, letter inversion $S_A$ to $S_H$, word concatenation to $\mu_H$ (and $\eta_H$ for an empty word), and $d^{\otimes m}$ to $\lambda^{\otimes m}$; thus $D(u)^\vee:H^{\otimes n}\to\one$ is precisely the central relator-evaluation box of Bobtcheva's morphism formula~\cite[Theorem~4.4 and Figure~4.3, p.~20]{Bobtcheva2026}. Ordering the $n$ petals of $L$ as $(a_1,\ldots,a_p,x_1,\ldots,x_{k_1},y_1,\ldots,y_{k_2},b_1,\ldots,b_q)$, $Z(W'_1)$ and $Z(W'_2):H^{\otimes p}\to H^{\otimes q}$ are both obtained from $D(u)^\vee$ and $D(v)^\vee$ by inserting $\Lambda:\one\to H$ into the $k_1+k_2$ interior slots and the first block of the fixed coevaluation $\one\to H^{\otimes q}\otimes H^{\otimes q}$ into the $q$ output slots while retaining its second block as output, in the order of the cited formula. Because $D(u)^\vee=D(v)^\vee$ as morphisms in $\C$ prior to these identical categorical compositions, $Z(W_1)=Z(W'_1)=Z(W'_2)=Z(W_2)$ without relying on global scalar tests.

When $p=q=0$, a closed one-vertex presentation complex $W=\langle x_1,\ldots,x_n\mid u_1,\ldots,u_m\rangle$ evaluates to
\begin{equation}\label{eq:closed-eval}
Z\bigl(\langle x_1,\ldots,x_n\mid u_1,\ldots,u_m\rangle\bigr) = L^{\otimes n}\circ D(u) \in \End_{\C}(\one)=k,
\end{equation}
where $L=\Lambda^\vee:A\to\one$. If $W$ is finite, connected, and contractible, any map $W\to\{*\}$ is a homotopy equivalence over $\Gamma=1$, hence simple because $\Wh(1)=0$, giving $Z(W)=Z(\{*\})=\id_\one=1$.
\end{proof}

\begin{remark}[Direct evaluation on balanced trivial-group presentations]\label{rem:balanced-trivial}
If $P=\langle x_1,\ldots,x_n\mid u_1,\ldots,u_n\rangle$ is a balanced presentation of the trivial group, Theorem~\ref{thm:change} evaluates~\eqref{eq:closed-eval} in one step without invoking the topological simple-homotopy criterion: over $L=\bigvee_{i=1}^n S^1_{x_i}$ ($\Pi=F_n$), both $u=(u_1,\ldots,u_n)$ and the free basis $v=(x_1,\ldots,x_n)$ normally generate $F_n$ ($\Gamma=1$), and $F_n/[F_n,F_n]\cong\Z^n$ relates $[u]$ to $[v]$ by an invertible exponent matrix $M\in\GL_n(\Z)$. Since $\Wh(1)=0$, Theorem~\ref{thm:change} gives $D(u)=D(x_1,\ldots,x_n)=d^{\otimes n}$, whence $L^{\otimes n}\circ D(u)=(L\circ d)^{\otimes n}=1$. As Example~\ref{ex:a5-control} demonstrates, $M\in\GL_n(\Z)$ alone does not imply $\ncl{u}_{F_n}=F_n$ and cannot replace normal generation.
\end{remark}

We conclude Section~\ref{sec:bordisms} by showing where ambient unimodularity of $\C$ itself legitimately enters: the canonical end of $\C$ in four-dimensional $2$-handlebody theory.

\begin{proposition}[Canonical end descent under identity twist]\label{prop:canonical-end}
Let $k$ be an algebraically closed field, and let $\C$ be a finite unimodular symmetric tensor category over $k$ equipped with the ribbon structure having identity twist $\theta_X=\id_X$ for all $X\in\C$. Let $E=\int_{X\in\C} X\otimes X^\vee$ be the canonical end of $\C$ with the Bobtcheva--Piergallini Hopf structure and Kerler--Lyubashenko functor $J_4:\fourHB\to\C$ of Beliakova and De Renzi~\cite[Definition~6.2, \S7.1, and Theorem~7.2]{BeliakovaDeRenzi2024}. Then both ribbon morphisms $v_\pm:\one\to E$ equal the unit $\eta_E$, so $J_4$ factors through Bobtcheva's spine functor $\fourHB\to\twoCW$~\cite[Theorem~5.5]{Bobtcheva2026} and assigns equal morphisms in $\C$ to connected four-dimensional $2$-handlebodies whose two-dimensional spines are simply homotopy equivalent relative to their boundary roses.
\end{proposition}

\begin{proof}
Because $k$ is algebraically closed and $\C$ is finite, unimodular, and ribbon, Beliakova and De Renzi~\cite[\S6.1, Definition~6.2, \S7.1, and Theorems~1.1 and~7.2]{BeliakovaDeRenzi2024} construct on $E=\int_{X\in\C} X\otimes X^\vee$ a normalized two-sided integral pair $(\lambda_E,\Lambda_E)$ with $\lambda_E\circ\Lambda_E=\id_\one$. In the defining diagrams for the ribbon morphisms $v_\pm:\one\to E$ (see pp.~27--28 of \texttt{arXiv:2105.02789v3} in~\cite{BeliakovaDeRenzi2024}) the $X$-component of $v_\pm$ is the coevaluation $\one\to X\otimes X^\vee$ twisted by $\theta_X^{\pm 1}$. Since $\theta_X=\id_X$, every $X$-component of $v_+$ and $v_-$ coincides with that of the unit $\eta_E:\one\to E$, so $v_+=v_-=\eta_E$ and multiplication by $v_\pm$ on $E$ is $\id_E$. By Bobtcheva's quotient theorem~\cite[Theorem~5.5]{Bobtcheva2026} (compare Faes and Manko~\cite[Proposition~5.8]{FaesManko2025} in the Hopf-module case), the quotient of the free braided Bobtcheva--Piergallini category by $\tau=\id$ on the generating object, with $\tau$ the ribbon endomorphism, is equivalent to the symmetric category $\mathsf{2Alg}$. This quotient corresponds to the spine functor under the respective presentation equivalences. In particular cocommutativity follows in the quotient. Thus $J_4:\fourHB\to\C$ factors as $\fourHB\to\twoCW\xrightarrow{Z_E}\C$ for a strong symmetric monoidal functor $Z_E$, and Corollary~\ref{cor:functors} applies.
\end{proof}

\begin{remark}[Withheld extensions]\label{rem:4d-limits}
Proposition~\ref{prop:canonical-end} concerns solely the canonical end $E$ of a symmetric category with identity twist (in $\VecCat_k$, $E=\one$). We make no claim here regarding quotient ends or integral transport in general non-symmetric braided ribbon categories, four-dimensional $3$-handle or homeomorphism invariance of general Kerler--Lyubashenko invariants, or extensions of Corollary~\ref{cor:functors} to arbitrary commutative base rings, derived categories, or categories of spectra.
\end{remark}

\section{Detecting infinite-order Whitehead torsion of finite groups}\label{sec:detection}

Throughout this section we work in $\C=\VecCat_k$ over a field $k$ of characteristic $p>0$. Let $\Gamma$ be a finite group, let $V$ be a finite-dimensional $k$-vector space of dimension $s=\dim_k V\ge 1$ carrying a linear representation $\rho:\Gamma\to\GL(V)$, and form the semidirect product finite group scheme
\[
G_V = \alpha_p(V)\rtimes\Gamma,
\qquad
(x,g)(y,h) = \bigl(x+\rho(g)y,\ gh\bigr),
\]
where $\alpha_p(V)$ is the first Frobenius kernel of the additive vector group on $V$. Choosing a basis of $V\cong k^s$, the coordinate algebra of $G_V$ is $A=\prod_{g\in\Gamma} e_g\,k[x_1,\ldots,x_s]/(x_1^p,\ldots,x_s^p)$. Define $d_V:=e_{1_\Gamma}\prod_{r=1}^s x_r^{p-1}\in A$; clearly $d_V\ne 0$ and $bd_V=\eps_A(b)d_V$.

\begin{proposition}[Frobenius-kernel determinant character]\label{prop:det}
Let $G_V=\alpha_p(V)\rtimes\Gamma$ with $s=\dim_k V\ge 1$ and $d_V$ as above.
\begin{enumerate}
\item Condition~\textup{(3)} of Theorem~\ref{thm:criterion} holds for $(G_V,d_V)$ if and only if $\det_k(\rho(g))^{p-1}=1$ for all $g\in\Gamma$.
\item Evaluating $\theta_{\Gamma,G_V}([M])$ at the canonical section $\sigma_0:\Gamma\to G_V(k)$, $g\mapsto(0,g)$, gives
\begin{equation}\label{eq:det-character}
\mathrm{ev}_{\sigma_0}\bigl(\theta_{\Gamma,G_V}([M])\bigr) = \det_k\bigl(\rho(M)\bigr)^{p-1} \in k^\times
\end{equation}
for every $m\ge 1$ and $M=(M_{ij})\in\GL_m(\Z\Gamma)$, where $\rho(M)=(\rho(M_{ij}))_{1\le i,j\le m}\in\GL_{ms}(k)$ extends $\rho$ linearly over $\Z\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any integer $N\ge 1$ and any matrix $C=(c_{rl})\in M_N(k)$, write $R_N=k[z_1,\ldots,z_N]/(z_1^p,\ldots,z_N^p)$. Because $\operatorname{char} k=p$, each linear form $w_r=\sum_{l=1}^N c_{rl}z_l$ satisfies $w_r^p=\sum_{l=1}^N c_{rl}^p z_l^p=0$ in $R_N$, so $z_r\mapsto w_r$ defines an augmented $k$-algebra endomorphism $\psi_C:R_N\to R_N$. Since the degree-$N(p-1)$ homogeneous piece of $R_N$ is one-dimensional with basis $\mu_{\mathrm{top}}:=\prod_{r=1}^N z_r^{p-1}$, there is a unique scalar $\Phi(C)\in k$ such that $\psi_C(\mu_{\mathrm{top}})=\Phi(C)\mu_{\mathrm{top}}$, and $\psi_{C_1 C_2}=\psi_{C_2}\circ\psi_{C_1}$ implies $\Phi(C_1 C_2)=\Phi(C_1)\Phi(C_2)$. On a diagonal matrix $C=\operatorname{diag}(\lambda_1,\ldots,\lambda_N)$, $\Phi(C)=\prod_{r=1}^N \lambda_r^{p-1}=(\det C)^{p-1}$ (including when some $\lambda_r=0$, as $p-1\ge 1$). On a permutation matrix $P_\pi$, $\psi_{P_\pi}(\mu_{\mathrm{top}})=\mu_{\mathrm{top}}$, matching $(\det P_\pi)^{p-1}=(\pm 1)^{p-1}=1$ in characteristic~$p$ (for odd $p$, $p-1$ is even; for $p=2$, $-1=1$). On an elementary transvection $E_{12}(c)$ ($z_1\mapsto z_1+cz_2$, $z_r\mapsto z_r$ for $r\ge 2$), $(z_1+cz_2)^{p-1}z_2^{p-1}\cdots z_N^{p-1}=\mu_{\mathrm{top}}$ because every term with $z_2^j$ ($j\ge 1$) multiplies $z_2^{p-1}$ to $0$ in $R_N$. Since every matrix in $M_N(k)$ factors into permutation matrices, transvections, and a diagonal matrix, $\Phi(C)=(\det C)^{p-1}$ for all $C\in M_N(k)$.

Now test Theorem~\ref{thm:criterion}\textup{(2)} on $G_V$: working componentwise as in Example~\ref{ex:alpha3-c4}, for $R$-points $a=(x,h)$ and $b=(y,g)$, $bab^{-1}=(y+\rho(g)x-\rho(ghg^{-1})y,\ ghg^{-1})$ lies on the identity component $ghg^{-1}=1_\Gamma$ if and only if $h=1_\Gamma$, where $bab^{-1}=(\rho(g)x,1_\Gamma)$. Thus $d_V(bab^{-1})=\Phi(\rho(g))d_V(a)=\det_k(\rho(g))^{p-1}d_V(a)$ on component $g$ of $b$, which equals $d_V(a)$ as a function on the full scheme (test on the universal truncated variables) for all $g\in\Gamma$ if and only if $\det_k(\rho(g))^{p-1}=1$ for all $g\in\Gamma$, proving~(1).

For~(2), let $\mathrm{ev}_{\sigma_0}:\Rep_\Gamma\to k$ classify $\sigma_0:\Gamma\to G_V(k)$. By Lemma~\ref{lem:coef}\textup{(1)}, $\mathrm{ev}_{\sigma_0}(\theta_{\Gamma,G_V}([M]))=\chi_k(S_{M,\sigma_0})$, where $S_{M,\sigma_0}:G_V^m\to G_V^m$ over $k$ uses $\sigma_0(g)=(0,g)$. In $B=A^{\otimes m}\cong\prod_{(g_1,\ldots,g_m)\in\Gamma^m} A_{g_1}\otimes\cdots\otimes A_{g_m}$, the canonical local idempotent $e$ of Lemma~\ref{lem:local} is $e_{1_\Gamma}^{\otimes m}$, projecting onto $\alpha_p(V)^m$ with coordinate ring $R_{ms}=k[x_{i,r}\mid 1\le i\le m,\ 1\le r\le s]/(x_{i,r}^p)$. On $\alpha_p(V)^m$, conjugation by $(0,g)$ is $\rho(g)$, inversion is $-1$, and group multiplication is vector addition, so $S_{M,\sigma_0}$ restricts on $\alpha_p(V)^m$ to the block linear map $\rho(M)\in\GL_{ms}(k)$, giving $\chi_k(S_{M,\sigma_0})=\Phi(\rho(M))=\det_k(\rho(M))^{p-1}$.
\end{proof}

\begin{example}[A relative homotopy equivalence separated under normalized Hopf data]\label{ex:c5-f16}
Let $\Gamma=C_5=\langle t\mid t^5=1\rangle$, and consider the classical unit and inverse of~\cite[Example~1.1.6(3), p.~19]{DGM2012}
\[
M = t + t^{-1} - 1 \in (\Z C_5)^\times,
\qquad
M^{-1} = t^2 + t^{-2} - 1
\]
(verified directly from $(t+t^4-1)(t^2+t^3-1)=(t^3+t^4+t+t^2)-(t+t^2+t^3+t^4)+1=1$ in $\Z C_5$). Put $\Pi=(\Z C_5,+)\rtimes C_5$ with the left regular action of $C_5$, choose a finite two-dimensional presentation complex $L$ for $\Pi$, let $a_0=(1,1)\in\Z C_5\rtimes C_5$ and $\tilde{t}=(0,t)$, and set $v=(a_0)$ and $u=((\tilde{t}a_0\tilde{t}^{-1})(\tilde{t}^{-1}a_0\tilde{t})a_0^{-1})$. Both $u$ and $v$ normally generate $\Z C_5\trianglelefteq\Pi$ with $[u]=M[v]$, and Lemma~\ref{lem:real} below constructs a homotopy equivalence $f:X_u\to X_v$ restricting to $\id_L$ with Whitehead torsion $[M]\in\Wh(C_5)$.

Work over $k=\F_{16}$ ($p=2$), pick $\zeta\in\F_{16}^\times$ of order~$5$ ($\zeta^4+\zeta^3+\zeta^2+\zeta+1=0$), and define $\rho:C_5\to\SL_2(\F_{16})$ by $\rho(t)=\operatorname{diag}(\zeta,\zeta^{-1})$. Since $\det\rho(t^j)=1$, $(G_V,d_V)$ satisfies Theorem~\ref{thm:criterion}\textup{(3)} by Proposition~\ref{prop:det}\textup{(1)}. Put $\beta=\zeta+\zeta^{-1}-1=\zeta+\zeta^{-1}+1\in\F_{16}$; in characteristic~$2$,
\[
\beta^2 + \beta + 1 = (\zeta^2+\zeta^{-2}+1)+(\zeta+\zeta^{-1}+1)+1 = \zeta^4+\zeta^3+\zeta^2+\zeta+1 = 0,
\]
so $\beta\in\F_4\setminus\F_2$ has order~$3$ and $\det(\rho(M))^{2-1}=\det\operatorname{diag}(\beta,\beta)=\beta^2\ne 1$. Evaluating $D(v)$ and $D(u)$ on the representation $\Pi\to G_V(\F_{16}[x,y]/(x^2,y^2))$ sending $a_0\mapsto((x,y),1)$ and $\tilde{t}\mapsto((0,0),t)$ yields
\[
D(v) = xy
\;\ne\;
\beta^2 xy = D(u)
\qquad\text{in } \F_{16}[x,y]/(x^2,y^2).
\]
By Theorem~\ref{thm:criterion}, no simple homotopy equivalence $X_u\to X_v$ can restrict to $\id_L$.
\end{example}

\begin{lemma}[Realization of invertible group-ring matrices for finite groups]\label{lem:real}
Let $\Gamma$ be a finite group, $m\ge 1$, and $M=(M_{ij})\in\GL_m(\Z\Gamma)$. There exist a finite connected two-dimensional CW complex $L$ with $\Pi=\pi_1(L,*)\cong((\Z\Gamma)^m,+)\rtimes\Gamma$, attaching tuples $u,v\in\Pi^m$ normally generating $N_0=(\Z\Gamma)^m$ with $\Pi/N_0\cong\Gamma$, and a homotopy equivalence $f:X_u\to X_v$ restricting to $\id_L$ whose relative cellular matrix is $M$ (so $\tau(f)=[M]\in\Wh(\Gamma)$). Moreover, for every field $k$ of characteristic $p>0$ and every representation $\rho:\Gamma\to\GL_s(k)$ ($s\ge 1$), evaluating $D(u)$ and $D(v)$ for $(G_V,d_V)$ on an explicit representation $\Pi\to G_V\bigl(k[x_{j,r}]/(x_{j,r}^p)\bigr)$ yields $D(v)=\prod_{j=1}^m\prod_{r=1}^s x_{j,r}^{p-1}\ne 0$ and $D(u)=\det_k(\rho(M))^{p-1}D(v)$.
\end{lemma}

\begin{proof}
Form $\Pi=N_0\rtimes\Gamma$ where $N_0=(\Z\Gamma)^m\cong\Z^{m|\Gamma|}$ carries the direct sum of $m$ copies of the left regular $\Gamma$-action. Because $\Gamma$ is finite and $N_0$ is finitely generated free abelian, $\Pi$ is finitely presented; fix a finite connected two-dimensional presentation complex $L$ for $\Pi$ with basepoint $*$. Let $v_j=(e_j,1_\Gamma)\in N_0$ ($1\le j\le m$) be the standard $\Z\Gamma$-basis elements, and write $\tilde{g}=(0,g)\in\Pi$ ($g\in\Gamma$) and $M_{ij}=\sum_{g\in\Gamma} m_{ij,g}g$. Define
\[
u_i := \prod_{j=1}^m \prod_{g\in\Gamma} \bigl(\tilde{g}\,v_j\,\tilde{g}^{-1}\bigr)^{m_{ij,g}} \in N_0
\qquad (1\le i\le m).
\]
Because $N_0$ is abelian, the factors commute and $u_i=(\sum_{j=1}^m M_{ij}e_j,1_\Gamma)$; since $M\in\GL_m(\Z\Gamma)$, both $v=(v_1,\ldots,v_m)$ and $u=(u_1,\ldots,u_m)$ generate $N_0$ as a $\Z\Gamma$-module, hence $\ncl{u}_\Pi=N_0=\ncl{v}_\Pi$ with $\Pi/N_0\cong\Gamma$ and $N_{0,\ab}=N_0$.

Choose based loops $\varphi_{v_j}$ and $\sigma_{\tilde{g}}$ in $L$ representing $v_j$ and $\tilde{g}$, attach $e^2_{v,j}$ along $\varphi_{v_j}$ to form $X_v$, and attach $e^2_{u,i}$ along the concatenated loop $\varphi_{u_i}=\prod_{j,g}(\sigma_{\tilde{g}}\cdot\varphi_{v_j}\cdot\sigma_{\tilde{g}}^{-1})^{m_{ij,g}}$ to form $X_u$. Remove one small open disc for each signed factor, using $|m_{ij,g}|$ copies. Cut from the basepoint to the holes along otherwise disjoint arcs in product order. Map each arc along $\sigma_{\tilde g}$, the corresponding hole boundary along $\varphi_{v_j}$ with the indicated sign (counterclockwise on the positive disc), and the outer boundary along $\varphi_{u_i}$. The cut disc has null boundary word in $L$ by construction, so the map extends over it and descends after regluing the arcs. Fill each hole by the corresponding signed target disc. Setting $f|_L=\id_L$ defines a continuous map $f:X_u\to X_v$. Because each factor $\tilde{g}v_j^{\pm 1}\tilde{g}^{-1}\in N_0$ has trivial image in $\Gamma$, lifting $\varphi_{u_i}$ to universal covers from $\tilde{*}$ returns to $\tilde{*}$ after every whiskered petal, while traversing $\sigma_{\tilde{g}}$ translates the petal basepoint to $g\cdot\tilde{*}$; hence $\tilde{f}_{\mathrm{rel}}([\tilde{e}^2_{u,i}])=\sum_{j=1}^m M_{ij}[\tilde{e}^2_{v,j}]$ in $C_2(\widetilde{X}_v,\widehat{L})$. Invertibility of $M$ makes $\tilde{f}_{\mathrm{rel}}$ an isomorphism on relative chains, so $\tilde{f}_*:H_*(\widetilde{X}_u;\Z)\to H_*(\widetilde{X}_v;\Z)$ is an isomorphism by the Five Lemma. Because $\widetilde{X}_u$ and $\widetilde{X}_v$ are simply connected CW complexes and $f_*:\pi_1(X_u,*)\to\pi_1(X_v,*)$ is $\id_\Gamma$, $f$ is a homotopy equivalence~\cite[Corollary~4.33 and Theorem~4.5]{Hatcher2002} restricting to $\id_L$ with $\tau(f)=[M]$ by Theorem~\ref{thm:change}.

Finally, over $R_p=k[x_{j,r}\mid 1\le j\le m,\ 1\le r\le s]/(x_{j,r}^p)$, send $v_j\mapsto(x_j,1_\Gamma)$ with $x_j=(x_{j,1},\ldots,x_{j,s})^{\mathsf{T}}\in\alpha_p(V)(R_p)$ and $\tilde{g}\mapsto(0,g)$. Equivariance and commutativity of $\alpha_p(V)(R_p)$ extend this uniquely to a homomorphism $\Pi\to G_V(R_p)$ sending $u_i\mapsto(\sum_{j=1}^m \rho(M_{ij})x_j,1_\Gamma)$, so $D(v)=\prod_{j=1}^m\prod_{r=1}^s x_{j,r}^{p-1}\ne 0$ and $D(u)=\det_k(\rho(M))^{p-1}D(v)$ as in Proposition~\ref{prop:det}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Take a number field $F$, a representation $W$ of $\Gamma$ over $F$ of dimension $d_W=\dim_F W$, and a maximal ideal $\mathfrak{p}\subset\mathcal{O}_F$ of residue characteristic~$p$ with residue field $k_{\mathfrak{p}}=\mathcal{O}_F/\mathfrak{p}$. Summing the $\Gamma$-translates of the $\mathcal{O}_{F,\mathfrak{p}}$-span of an $F$-basis of $W$ produces a $\Gamma$-stable free $\mathcal{O}_{F,\mathfrak{p}}$-lattice $\mathcal{L}_{\mathfrak{p}}\subset W$, with dual lattice $\mathcal{L}_{\mathfrak{p}}^\vee\subset W^\vee$ and reductions $\overline{W}=\mathcal{L}_{\mathfrak{p}}/\mathfrak{p}\mathcal{L}_{\mathfrak{p}}$ and $\overline{W}^\vee\cong\mathcal{L}_{\mathfrak{p}}^\vee/\mathfrak{p}\mathcal{L}_{\mathfrak{p}}^\vee$. On $V=\overline{W}\oplus\overline{W}^\vee$, $\det_{k_{\mathfrak{p}}}(\rho_V(g))=\det(\rho_{\overline{W}}(g))\det(\rho_{\overline{W}}(g))^{-1}=1$ for all $g\in\Gamma$, so Proposition~\ref{prop:det} proves~(1) (if $d_W=0$, the scheme is the constant $\Gamma$, its normalized functional is summation, and $T=0$ gives the trivial character as required).

Fix $M\in\GL_m(\Z\Gamma)$. The matrices $M$ and $M^{-1}$ both preserve $\mathcal{L}_{\mathfrak{p}}^{\oplus m}$ and $(\mathcal{L}_{\mathfrak{p}}^\vee)^{\oplus m}$ for every finite prime $\mathfrak{p}$ of $\mathcal{O}_F$, so $a_W(M):=\det_F(W(M))$ and $a_{W^\vee}(M):=\det_F(W^\vee(M))$ belong to $\bigcap_{\mathfrak{p}}\mathcal{O}_{F,\mathfrak{p}}^\times=\mathcal{O}_F^\times$, independently of the chosen lattices, and $\det_{k_{\mathfrak{p}}}(\rho_V(M))^{p-1}=\overline{b_W(M)}^{\,p-1}\in k_{\mathfrak{p}}^\times$ where $b_W(M):=a_W(M)a_{W^\vee}(M)\in\mathcal{O}_F^\times$. Choose any complex embedding $\iota:F\hookrightarrow\CC$, and pick a $\Gamma$-invariant Hermitian inner product on $\CC\otimes_{F,\iota} W$. In a unitary orthonormal basis and its dual basis, $\rho_{W^\vee}(g)=(\rho_W(g)^{-1})^{\mathsf{T}}=\overline{\rho_W(g)}$ entrywise for every $g\in\Gamma$. Because the entries of $M$ have integer (hence real) coefficients in $\Z\Gamma$, linear extension gives $\iota(W^\vee(M))=\overline{\iota(W(M))}$ entrywise on $m d_W\times m d_W$ matrices, whence $\iota(a_{W^\vee}(M))=\overline{\iota(a_W(M))}$ and
\[
\iota\bigl(b_W(M)\bigr) = \bigl|\iota\bigl(a_W(M)\bigr)\bigr|^2 \in \R_{>0} .
\]
For $M=(\pm g)$ ($g\in\Gamma$), $\iota(b_W(\pm g))=|\det(\pm\rho_W(g))|^2=1$, so $[M]\mapsto\iota(b_W(M))$ is a homomorphism $\Wh(\Gamma)\to\R_{>0}$. Because $\R_{>0}$ is torsion-free and $\iota$ is injective, every torsion class $[M]\in\Wh(\Gamma)_{\tors}$ satisfies $b_W(M)=1$ in $F$ and hence $\overline{b_W(M)}^{\,p-1}=1$ at every prime $\mathfrak{p}$.

For the converse take a matrix $M$ whose class in $\Wh(\Gamma)$ has infinite order and put $n=|\Gamma|$. Choose a finite Galois extension $E\subset\CC$ of $\Q$ containing a primitive $n$-th root of unity $\zeta_n$ that splits the semisimple group algebra $\Q\Gamma$, so $E\Gamma\cong\prod_{l=1}^t M_{n_l}(E)$ with irreducible $E[\Gamma]$-modules $W_1,\ldots,W_t$. Such a field exists by splitting the group algebra over $\overline{\Q}$ and taking a finite Galois extension containing the coefficients of the splitting and its inverse, together with $\zeta_n$. Suppose for contradiction that $b_{W_l}(M)=1$ for every $1\le l\le t$. Because $\Gal(E/\Q)$ permutes $\{W_1,\ldots,W_t\}$ up to isomorphism with $a_{W_l^\sigma}(M)=\sigma(a_{W_l}(M))$, every Galois conjugate $\sigma(a_{W_l}(M))$ ($\sigma\in\Gal(E/\Q)$) satisfies $|\sigma(a_{W_l}(M))|^2=\sigma(b_{W_l}(M))=1$. Thus $a_{W_l}(M)\in\mathcal{O}_E^\times$ is an algebraic integer all of whose conjugates over $\Q$ have modulus~$1$; the characteristic polynomials over $\Q$ of $a_{W_l}(M)^k$ ($k\ge 1$) are monic in $\Z[X]$ of degree $[E:\Q]$ with bounded coefficients, so only finitely many powers occur and each $a_{W_l}(M)$ is a root of unity. Since $K_1(E\Gamma)\cong\prod_{l=1}^t K_1(M_{n_l}(E))\xrightarrow{\sim}(E^\times)^t$ via $(\det_{W_l})_{l=1}^t$, the image in $K_1(E\Gamma)$ of the actual matrix class $[M]_{\Z}\in K_1(\Z\Gamma)$ has finite order $r_1\ge 1$. Choosing a $\Q$-basis of $E$ identifies restriction of scalars $i^*:K_1(E\Gamma)\to K_1(\Q\Gamma)$ after extension $i_*:K_1(\Q\Gamma)\to K_1(E\Gamma)$ with block-diagonal multiplication by $[E:\Q]$ on the abelianized stable linear group. Thus the image of $[M]_{\Z}^{r_1[E:\Q]}$ in $K_1(\Q\Gamma)$ is trivial. Because $SK_1(\Z\Gamma)=\ker(K_1(\Z\Gamma)\to K_1(\Q\Gamma))$ is finite for every finite group $\Gamma$~\cite[Remark~5.19]{KreckLueck2005}, the class in $\Wh(\Gamma)$ would be torsion, a contradiction. For general background on finite groups see~\cite{Oliver1988}.

Therefore, if $[M]\notin\Wh(\Gamma)_{\tors}$, some irreducible $E[\Gamma]$-module $W=W_l$ has $b:=b_W(M)\ne 1$. Since $b\in\mathcal{O}_E^\times\cap\R_{>0}$ and $\mathcal{O}_E^\times\cap\Q=\{\pm 1\}$, $b$ cannot be rational: $b\notin\Q$. Furthermore, for every $k\ge 1$, $W(M)^k=W(M^k)$ has trace $\sum_{i=1}^m\operatorname{tr}_W(W((M^k)_{ii}))=\sum_{i=1}^m\chi_W((M^k)_{ii})\in\Z[\zeta_n]$, because every eigenvalue of $g\in\Gamma$ on $W$ satisfies $\lambda^n=1$. Newton's identities express $a_W(M)=\det_E(W(M))$ (and likewise $a_{W^\vee}(M)$) as a $\Q$-polynomial in these power-sum traces, so $b\in\Q(\zeta_n)\setminus\Q$.

Let $U:=\{\bar{c}\in(\Z/n\Z)^\times\mid \sigma_{\bar{c}}(b)=b\}$, where $\sigma_{\bar{c}}\in\Gal(\Q(\zeta_n)/\Q)$ sends $\zeta_n\mapsto\zeta_n^c$. Because $b\notin\Q$, $U$ is a proper subgroup of $(\Z/n\Z)^\times$. Infinitely many primes $p\nmid n$ have residue class $(p\bmod n)\notin U$: otherwise, listing all such primes as $q_1,\ldots,q_r$ and choosing $a_0\in\Z$ with $(a_0\bmod n)\in(\Z/n\Z)^\times\setminus U$, the Chinese remainder theorem provides an integer $N>1$ satisfying $N\equiv a_0\pmod n$ and $N\equiv 1\pmod{q_1\cdots q_r}$; every prime factor $p$ of $N$ then satisfies $p\nmid n$ and $p\notin\{q_1,\ldots,q_r\}$, so $(p\bmod n)\in U$ and hence $(N\bmod n)\in U$, contradicting $(a_0\bmod n)\notin U$.

Write $D_0 b=\sum_{j=0}^{n-1} c_j\zeta_n^j$ with $D_0\in\Z_{>0}$ and $c_j\in\Z$, and set
\[
\Delta_b := \prod_{\substack{\sigma\in\Gal(\Q(\zeta_n)/\Q) \\ \sigma(b)\ne b}} \mathrm{N}_{\Q(\zeta_n)/\Q}\bigl(\sigma(b)-b\bigr) \in \Q^\times .
\]
Discard the finitely many primes $p$ dividing $n D_0$ or the numerator or denominator of $\Delta_b$. For every remaining prime $p$ with $(p\bmod n)\notin U$ and every prime ideal $\mathfrak{P}\subset\mathcal{O}_E$ above $p$, Fermat's congruence $c^p\equiv c\pmod p$ for integers $c$, applied to the coefficients in $k_{\mathfrak{P}}=\mathcal{O}_E/\mathfrak{P}$ gives
\[
\bar{D}_0\,\overline{b}^{\,p} = (\bar{D}_0\overline{b})^p = \sum_{j=0}^{n-1} \bar{c}_j^{\,p}\bar{\zeta}_n^{\,pj} = \sum_{j=0}^{n-1} \bar{c}_j\bar{\zeta}_n^{\,pj} = \bar{D}_0\,\overline{\sigma_p(b)},
\]
so $\overline{b}^{\,p}=\overline{\sigma_p(b)}$ since $\bar{D}_0\ne 0$. Because $\sigma_p(b)\ne b$ and $p$ does not divide the norm of $\sigma_p(b)-b$, we have $\sigma_p(b)-b\notin\mathfrak{P}$, hence $\overline{b}^{\,p}=\overline{\sigma_p(b)}\ne\overline{b}$ in $k_{\mathfrak{P}}$. Dividing by $\overline{b}\in k_{\mathfrak{P}}^\times$ yields $\overline{b}^{\,p-1}\ne 1$. Applying Lemma~\ref{lem:real} once to $M$ produces a single relative equivalence $f:X_u\to X_v$ over a single finite two-dimensional $L$ on which $(G_V,d_V)$ satisfies $D(u)\ne D(v)$ in every such residue characteristic~$p$, completing~(2) and~(3).
\end{proof}

\begin{remark}[Norm-prime exclusion, cyclic groups, and open torsion questions]\label{rem:detection-scope}
Four remarks clarify the sharpness and boundaries of Theorem~\ref{thm:finite}:
\begin{enumerate}
\item \emph{Necessity of excluding norm primes of $\sigma(b)-b$:} For the $C_5$ unit $M=t+t^{-1}-1$ of Example~\ref{ex:c5-f16} and $W$ with $\rho_W(t)=\zeta_5$, $\gamma=\zeta_5+\zeta_5^{-1}-1$ satisfies $\gamma^2+3\gamma+1=0$, so $b=b_W(M)=\gamma^2$ satisfies $b^2-7b+1=0$ of discriminant $45=3^2\cdot 5$ and stabilizer $U=\{\pm 1\}\subset(\Z/5\Z)^\times$. Although $p=3\equiv 3\pmod 5$ lies outside $U$, $3$ divides $\mathrm{N}_{\Q(\sqrt{5})/\Q}(\sigma_3(b)-b)=-45$ (the conjugates of the difference are $\pm\sqrt{45}$). Modulo~$3$, $X^2-7X+1\equiv(X+1)^2$, giving $\bar{b}=-1\in\F_3^\times$ and $\bar{b}^{\,3-1}=(-1)^2=1$. At every prime $p\equiv 2,3\pmod 5$ other than~$3$ ($p=2,7,13,17,23,\ldots$), Frobenius exchanges the two distinct roots by the preceding cyclotomic calculation (here $D_0=1$), so $X^2-7X+1$ is irreducible over $\F_p$. Hence $\bar{b}\in\F_{p^2}\setminus\F_p$ and $\bar{b}^{\,p-1}\ne 1$.
\item \emph{Finite cyclic groups:} When $\Gamma$ is finite cyclic, $\Wh(\Gamma)_{\tors}=0$~\cite[Remark~5.19]{KreckLueck2005}, so the section evaluations of Theorem~\ref{thm:finite} detect \emph{every} nonzero element of $\Wh(\Gamma)$.
\item \emph{Torsion classes in $\Wh(\Gamma)$:} Theorem~\ref{thm:finite}\textup{(2)} characterizes the kernel of the section evaluations for $V=\overline{W}\oplus\overline{W}^\vee$; whether full unspecialized internal characters $\theta_{\Gamma,G}:\Wh(\Gamma)\to |\Rep_\Gamma|^\times$ for other normalized pairs $(A,d)$ can detect nonzero classes in $\Wh(\Gamma)_{\tors}$ remains open here.
\item \emph{What the marking detects.} Lemma~\ref{lem:real} compares products with $L$ fixed. In fact we may realize every matrix there with the same two spaces simply equivalent after forgetting the marking. Start with the constructed base $L_0$ and use $L=L_0\vee\bigvee_{j=1}^m S^2$. Its fundamental group and the products are unchanged. Extend $f$ by the identity on the new spheres to retain the marked comparison. For a different comparison fixing only $L_0$, use the same $f$ on the old space and map the new spheres by the matrix $M^{-1}$, pinching each into signed spheres whiskered by loops of $L_0$ as in Lemma~\ref{lem:real}. The relative matrix over $L_0$ is $M\oplus M^{-1}$. The same cover argument gives a homotopy equivalence, now of zero torsion, hence a simple equivalence by~\cite[Theorem~6.15(1)]{KreckLueck2005}. Thus whenever the products differ, the requirement to fix $L$ is essential. In particular this supplies such a choice of base for Example~\ref{ex:c5-f16}.

There is a separate vanishing argument for the tests of Theorem~\ref{thm:finite} at positive dimension $s$. For \emph{any} presentation complex $L$ of the group in Lemma~\ref{lem:real}, let $n=|\Gamma|$ and suppose $mn\ge3$, which includes Example~\ref{ex:c5-f16}. The connected $n$-sheeted cover corresponding to $N_0$ has fundamental group $\Z^{mn}$. A map to the $mn$-torus inducing this isomorphism surjects on rational $H_2$. Indeed a classifying space can be built from the cover by attaching cells of dimension at least three, and the torus is such a classifying space up to homotopy~\cite[Example~4.16, Theorem~1B.8 and Proposition~1B.9]{Hatcher2002}. Consequently
\[
 n\chi(L)\ \ge\ 1-mn+\binom{mn}{2}>0,\qquad
 \chi(X_u)=\chi(X_v)=\chi(L)+m>1 .
\]
In either one-vertex closed presentation there are more relators than generators. On each choice of discrete components, additive word coordinates are homogeneous linear forms in the generator variables by the semidirect product law. Every relator delta is zero or homogeneous of degree $s(p-1)$. The full product is thus zero, since its required degree exceeds the top degree of the truncated ring. This happens before applying~\eqref{eq:closed-eval}. This argument takes place in the free generator algebra, before imposing the base equations. Field-point vanishing alone would not suffice.
\end{enumerate}
\end{remark}

\section{Verification, reproducibility, and formalization boundaries}\label{sec:checks}

Table~\ref{tab:finite-checks} gives finite checks in Python~3.12.3. The computations use exact field and polynomial operations. For the prime list, trial division through the integer square root suffices. The supporting files include a replay and separate checks of the annulus direction, the free $A_5$ example, Remark~\ref{rem:sc-comparison}, noncommuting matrix order and the signed norm.

\begin{table}[htbp]
\centering
\caption{Summary of exact finite algebraic verification checks.}\label{tab:finite-checks}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{2.65cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
Module & Target statement & Exact finite check performed \\
\midrule
$\alpha_3\rtimes C_4$ forms & Prop.~\ref{prop:ambient-counterexample}\textup{(2)}, Ex.~\ref{ex:alpha3-c4} & $144\times 12$ systems over $\F_9$: $\dim\Ann_A(I)=1$, $\dim\ker_{\mathrm{left}}=1$, $\dim\ker_{\mathrm{right}}=1$, joint $\dim=0$, $L_{\mathrm{right}}\circ S_A=L_{\mathrm{left}}$, $S_A(d)=d$. \\
$\alpha_3\rtimes C_4$ points & Prop.~\ref{prop:ambient-counterexample}\textup{(1)}, Ex.~\ref{ex:alpha3-c4} & All $324^2=104{,}976$ ordered $\F_9[t]/(t^3)$-point conjugations: $11{,}664$ discrepancies; $a=(t,0),b=(0,1)$ gives $t^2$ vs.\ $2t^2=-t^2$. \\
$C_5$ over $\F_{16}$ & Prop.~\ref{prop:det}, Ex.~\ref{ex:c5-f16} & Exact inverse of $M=t+t^{-1}-1$ in $\Z C_5$; $D(v)=xy$ vs.\ $D(u)=\beta^2 xy$; all $256$ matrices in $M_2(\F_4)$ and $65{,}536$ products (including singular matrices). \\
$\GL_2(\F_3)$ blocks & Prop.~\ref{prop:matrix}\textup{(1)}, Prop.~\ref{prop:det}\textup{(2)} & $1{,}920$ noncommuting ordered pairs in $\GL_2(\F_3)$ and $4{,}608$ block matrices in $M_4(\F_3)$ matched against degree-$8$ top monomials $(\det M)^2\bmod 3$. \\
Base controls & Cor.~\ref{cor:functors}, Ex.~\ref{ex:a5-control}, Prop.~\ref{prop:sadofschi-costa} & $A_5$ normal-closure failure; $12$ rank-$2$ presentations and $1{,}500$ stabilizations on $\alpha_2(\F_{16}^2)\rtimes C_5$; $25$ diagonal Sadofschi Costa samples plus base-violating control. \\
Multi-prime $C_5$ & Thm.~\ref{thm:finite}, Rem.~\ref{rem:detection-scope}\textup{(1)} & Reductions of $b^2-7b+1=0$ across primes $p\le 97$, $p\ne5$: $\bar{b}^{\,p-1}=1$ for $p\equiv\pm 1\pmod 5$ and at discriminant prime $p=3$; $\bar{b}^{\,p-1}\ne 1$ for all $p\equiv 2,3\pmod 5$, $p\ne 3$. \\
\bottomrule
\end{tabular}
\end{table}
\subsection*{Reproducing the checks}
Use $\F_9=\F_3[i]/(i^2+1)$ and $\F_{16}=\F_2[z]/(z^4+z^3+z^2+z+1)$ with $\zeta=z$ in the second field. In~\eqref{eq:alpha3-coproduct}, for each of the twelve basis inputs record all twelve output coefficients of each functional equation~\eqref{eq:two-sided-functional} before normalization. Stack the two systems for the joint kernel. The annihilator test uses the same indexing for $bd-\eps_A(b)d$. A discrepancy at an ordered point pair requires a nonzero linear coefficient of $a$ on component zero and odd component for $b$, giving $(8\cdot9)(2\cdot9^2)$ pairs.

In characteristic two, store square-free monomials by subsets, killing products with intersecting supports. For $C_5$ take $2$-by-$2$ matrices over $\F_4$ acting identically on the two coordinates of each variable pair, so the top coefficient is the square of the determinant. Compare also all ordered products. For $A,B\in\GL_2(\F_3)$ multiply the squares of the four row forms modulo cubes for the block matrix with rows $(I+C,A)$ and $(B,I)$, taking both $C=AB$ and $C=0$. Compare to the squared determinant. For primes $p\le97$ other than $5$, use the roots of $X^2-7X+1$ in $\F_p$ when present and otherwise compute in the quadratic quotient. Thirteen primes detect and eleven give unity.

For the base tests take the action of Example~\ref{ex:c5-f16} with independent variable pairs at each generator. With capitals denoting inverses, use the following twelve ordered pairs in $x,y$ (here $R_i=y^ix^2y^{-i}x^{-1}$):
\[
\begin{gathered}
(x,y),\ (xxYYY,xyxYXY),\ (YYXyXYx,YXyXYxYXyx),\\
(XXYYYYYxyyyy,XYYYXXY),\ (xxxYYYY,xyxYXY),\\
(yXYXyxx,YYxyXyx),\ (xxxYYYYY,xxxYXYX),\\
(xx,y),\ (xxxxx,y),\ (R_i,yR_i)\quad(i=2,3,4).
\end{gathered}
\]
Compare the product over the $25$ choices of components before and after conjugating the first row by $y$, multiplying it by the second, inverting it, or swapping rows. Adding a generator $z$ and relator $z$ multiplies the old product by $d_V(z)$, also after appending $z$ to the first word. This gives $12\cdot25\cdot5$ stabilized cases. For Proposition~\ref{prop:sadofschi-costa}, set $a=b$ and $c=d'$ on the same $25$ component choices, then vary off the base equations as in Remark~\ref{rem:sc-comparison}. These samples do not exhaust the representation scheme.
\subsection*{Archived Lean context and open formalization obligations}
The private project records a Lean~4.34.1 replay of $237$ declarations and $68$ sanity controls for a separate development, \texttt{Frontier.\allowbreak NonTannakian2Alg}. The following five earlier results supply context only.
\begin{enumerate}
\item \texttt{relUniversalCollapse} gives a common fixed witness and true evaluation for any word list under the specified relational axioms. The category of sets and relations is outside our abelian setting.
\item \texttt{integralUniqueness} gives $f=(f\Lambda)\lambda$ for left integral forms $f$ on a braided Hopf object given an antipode with a specified $S'$ satisfying $S\circ S'=\id$, $(\id\otimes\lambda)\Delta=\eta\lambda$, $\mu(\id\otimes\Lambda)=\Lambda\eps$, $\lambda\Lambda=\id$ and $\lambda S=\lambda$. Two-sidedness of $\Lambda$ is not an input.
\item \texttt{localSocleFixedPoint} treats an augmented $k$-algebra, possibly noncommutative, with nilpotent augmentation ideal $I$. Its left socle is a line generated by $d$, with a functional on the algebra taking $d$ to $1$. An endomorphism preserving $I$ and inducing the identity on $I/I^2$ fixes $d$.
\item \texttt{kostantFoxKernelVanishing} concerns a balanced presentation, any group $G$, and a homomorphism killing the relators whose composite with the linear representation is nontrivial. The twisted Fox determinant vanishes. Separately, \texttt{kostantTrivialGroupCollapse} gives value $1$ for the defined Kostant sum with finite $G$, even representation dimension, only the trivial $G$-solution, and exponent determinant $\pm1$.
\end{enumerate}
None constructs the internal representation algebra, the local summand in general, the torsion character, or the topological comparisons of this paper.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}